\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,multicol,xcolor,enumitem}
\usepackage[a4paper,top=14.5mm,bottom=13mm,left=24mm,right=15mm,
  headheight=15pt,headsep=13pt,footskip=19pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=red,
  urlcolor=red,linktoc=all,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{conj}[thm]{Conjecture}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Der}{Der}
\DeclareMathOperator{\Frac}{Frac}
\title[Markov uniqueness for large coefficients]{The Markov uniqueness conjecture for generalized\\
Markov--Hurwitz equations with large coefficients}
\author{Jinfeng Li}
\address{School of Mathematical Sciences, University of Science and Technology of China, 96 Jinzhai Road, Baohe District, Hefei, Anhui 230026, China}
\email{\href{mailto:beez@mail.ustc.edu.cn}{beez@mail.ustc.edu.cn}}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}
\date{December 27, 2026}
\hypersetup{pdftitle={The Markov uniqueness conjecture for generalized Markov-Hurwitz equations with large coefficients},pdfauthor={Jinfeng Li and Qiyue Tang}}
\makeatletter
\let\SavedAddresses\@setaddresses
\def\@setaddresses{\begingroup\hypersetup{urlcolor=blue}\SavedAddresses\endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  {\normalparindent}{.6\linespacing\@plus.7\linespacing}{-.5em}%
  {\normalfont\bfseries}}
\AtBeginDocument{%
  \setlength{\normalparindent}{12pt}\setlength{\parindent}{12pt}
  \setlength{\abovedisplayskip}{5pt plus 2pt minus 2pt}
  \setlength{\belowdisplayskip}{5pt plus 2pt minus 2pt}
  \setlength{\abovedisplayshortskip}{0pt plus 2pt}
  \setlength{\belowdisplayshortskip}{3pt plus 2pt minus 1pt}}
\renewcommand{\tableofcontents}{%
  \par\vspace{-13pt}\centerline{\scshape Contents}
  \begingroup\setlength\columnsep{6mm}\setlength\multicolsep{4pt}
  \def\@dotsep{4}\setlength\parindent{0pt}
  \renewcommand*\l@section[2]{\begingroup\bfseries\@dottedtocline{1}{0pt}{0pt}{##1}{##2}\endgroup}
  \renewcommand*\l@subsection[2]{\@dottedtocline{2}{1em}{0pt}{##1}{##2}}
  \begin{multicols}{2}\fontsize{7.5}{9.2}\selectfont\setTrue{toc}\makeatletter
  \@input{\jobname.toc}\end{multicols}
  \if@filesw\csname newwrite\endcsname\tf@toc\immediate\openout\tf@toc\jobname.toc\relax\fi
  \endgroup}
\makeatother
\begin{document}
\begin{abstract}
For each $n\ge3$ and all sufficiently large integers $k$, we prove that
the largest coordinate determines a positive integral solution of
$\sum_i x_i^2+k\sum_i\prod_{j\ne i}x_j=n(k+1)\prod_i x_i$
up to permutation.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}\label{sec:intro}
Let $n\ge3$ and $k\ge0$ be integers. Consider the symmetric generalized Markov--Hurwitz equation
\begin{equation}\label{eq:main}
 \sum_{i=1}^n x_i^2+k\sum_{i=1}^n\prod_{j\ne i}x_j
   =n(k+1)\prod_{i=1}^n x_i,\qquad
 1\le x_1\le\cdots\le x_n,\quad x_i\in\Z .
\end{equation}
For each positive integer $M$, let $r_{n,k}(M)$ denote the number of solutions
of \eqref{eq:main} with $x_n=M$. We call $M$ a repeated maximum if
$r_{n,k}(M)\ge2$. Chen, Jia and Wu proposed the following conjecture.

\begin{conj}[{\cite[Conjecture 5.1, first part]{CJW}}]\label{conj:sym}
For all $n\ge3$, $k\ge0$ and $M\ge1$, one has $r_{n,k}(M)\le1$.
\end{conj}

\begin{thm}\label{thm:main}
For every integer $n\ge3$ there exists an integer $K(n)$ such that
$r_{n,k}(M)\le1$ for every integer $k>K(n)$ and every $M\ge1$.
\end{thm}

In particular, the set of coefficients admitting a repeated maximum
is finite in each dimension.

\subsection{Markov triples}
Markoff \cite{Mar79,Mar80} associated the equation
$a^2+b^2+m^2=3abm$ with the minima of indefinite binary quadratic forms.
For a form $Q$ of positive discriminant $\delta$, the normalized minimum
is $\inf_{(u,v)\in\Z^2\setminus\{(0,0)\}}|Q(u,v)|/\sqrt\delta$.
In the discrete part above $1/3$ the values are
$m/\sqrt{9m^2-4}$, where $m$ is the largest entry of a Markov triple.
Frobenius \cite{Fro} asked in 1913 whether $m$ determines the triple up to
permutation. The two roots in the last coordinate are $m$ and $3ab-m$.
Except at $(1,1,1)$ the smaller root gives a predecessor. Specifying
$m$ alone leaves both $a$ and $b$ to be recovered.

In the classical case a root exchange preserves all three pairwise
gcds, since $3ab-m\equiv-m$ modulo both $a$ and $b$. Descent to $(1,1,1)$ gives $\gcd(a,m)=1$ and hence
$(ba^{-1})^2\equiv-1\pmod m$ for $m>1$. The same equation gives
\[
 m^2+(a-b)^2=ab(3m-2),\qquad m^2+(a+b)^2=ab(3m+2).
\]
Baragar \cite{Bar} proved uniqueness if one of $m,3m-2,3m+2$ is
a prime, twice a prime or four times a prime. For a prime maximum
see also Button \cite{But}. Lang and Tan \cite{LT} treated prime powers.

\newgeometry{top=14.5mm,bottom=13mm,left=13mm,right=13mm,
  headheight=15pt,headsep=13pt,footskip=19pt}
Zagier \cite{Zag} counted triples of maximum at most $X$, obtaining
an asymptotic $C\log^2(3X)+O(\log X(\log\log X)^2)$ with an
explicit positive constant $C$. A repeated maximum contributes once
for each representing triple to this count. Chen \cite{Che}
obtained the same leading term for the number of distinct maxima.
Doan \cite{Doa} gave an explicit upper bound for the exceptional maxima.
For subsequent bounds see Fang, Li, Liao, Lu and Tang \cite{FLLLT}.

\subsection{The generalized equations}
Hurwitz \cite{Hur} considered the equation
$\sum_i x_i^2=a\prod_i x_i$ in arbitrary dimension. The all-one
solution singles out $a=n$. The substitution
$x_i\mapsto a\prod_{j\ne i}x_j-x_i$ preserves the equation.
Baragar \cite{BarExp} studied the exponent governing the growth of its
solution set. Gamburd, Magee and Ronan \cite{GMR} obtained an asymptotic
formula for the number of integral points in the nonexceptional orbits
of Markoff--Hurwitz varieties. Their equation allows an additive
constant on the right. In \eqref{eq:main} the extra terms have
degree $n-1$. For $n=4$ and $k>0$, fixing two entries gives a conic
whose centre depends on both fixed entries.

For triples, Gyoda and Matsushita \cite{GM} introduced a generalization
using generalized cluster algebras. In the symmetric case their equation is
\[
 a^2+b^2+m^2+k(ab+bm+ma)=3(k+1)abm .
\]
Gyoda and Maruyama \cite[Conjecture 1.8]{GMar} formulated the uniqueness
question for these triples. They used the roots of
$t^2+kt+1\equiv0\pmod m$ to prove uniqueness when $m$ is a prime
or twice a prime \cite[Theorems 1.5 and 1.6]{GMar}. A uniform bound on repeated maxima and their coefficients
in three variables is given in the preprint of Lu and Tang
\cite[Theorem 1.2]{LuT}. Their bound is
$\max\{k,m\}<2^{2^{2^{70}}}$ for every repeated maximum $m$.
In particular this gives Theorem~\ref{thm:main} for $n=3$ with an explicit bound.

Chen, Jia and Wu \cite{CJW} considered
\[
 \sum_{i=1}^n x_i^2+\sum_{i=1}^n\lambda_i\prod_{j\ne i}x_j
 =\left(n+\sum_{i=1}^n\lambda_i\right)\prod_{i=1}^n x_i .
\]
They related growth along sequences of root exchanges to the additive
recursion obtained by replacing one logarithm by the sum of the others.
Taking all $\lambda_i=k$ gives \eqref{eq:main}.
Their Conjecture~5.1 also asks whether equality of the coefficients is
necessary for uniqueness. Their example in Section~5 illustrates the
role of symmetry. For $(\lambda_1,\lambda_2,\lambda_3)=(2,0,4)$ the triples
$(1849,37,6)$ and $(1849,386,1)$ have the same maximum. Indeed,
\[
\begin{aligned}
1849^2+37^2+6^2+2\cdot37\cdot6+4\cdot1849\cdot37
 &=3694302=9\cdot1849\cdot37\cdot6,\\
1849^2+386^2+1+2\cdot386+4\cdot1849\cdot386
 &=6423426=9\cdot1849\cdot386 .
\end{aligned}
\]

For fixed $n,k$ set $T(X)=\sum_{M\le X}r_{n,k}(M)$ and
$D(X)=\#\{M\le X:r_{n,k}(M)>0\}$. Tang \cite[Theorem 5]{Tang}
proved that $T(X)-D(X)=o(T(X))$. Since
\[
 T(X)-D(X)=\sum_{\substack{M\le X\\r_{n,k}(M)>1}}(r_{n,k}(M)-1),
\]
this estimate permits a sparse set of repeated maxima.
For each fixed $n\ge4$, Theorem~\ref{thm:main} gives $T(X)=D(X)$ for
every $X$ as soon as $k>K(n)$.

\subsection{Outline of the proof}
Suppose that arbitrarily large coefficients admit a repeated maximum.
For each of them choose the least such maximum $H$. Starting with
$(1,\ldots,1)$, every fixed canonical ascending word of exchanges gives a polynomial in $k$.
In Section~\ref{sec:descent} we recover the word from its last polynomial by separating its roots
after a change of variable. It follows that $H$ grows faster than every
fixed power of $k$.

We compare logarithms of coordinates with $\log H$. After finitely many
steps of descent the number of coordinates of positive limiting weight
stabilizes. We call these coordinates active. The others belong to a field
$K$ of elements of negligible height. With $r+1$ active coordinates, the
active field $E$ has transcendence degree $r$ over $K$.

The arithmetic input is OpenAI's bound for logarithmic Jacobians
\cite{OAI}, stated in the form used here in Section~\ref{sec:arithmetic}.
It yields derivations which control weights and denominators.
For $r\ge2$, Sections~\ref{sec:divisors}--\ref{sec:directions} show that their values at any
$m\in E\setminus K$ span a space of dimension $r$ over $K$.
The key step is to compute the weight of an ideal by counting its
common zeros on generic conics. Taking $m=H$ identifies the two active
fields and then their coordinate rings, by the closure results of
Section~\ref{sec:closure}. In Sections~\ref{sec:rings} and~\ref{sec:recover}
we compare the two presentations of this ring and recover the exchanges
by a specialization with two coordinates having poles.

When only two coordinates are active, their equation is a conic.
In Section~\ref{sec:conic} differentiation gives an identity of Laurent polynomials in a common
parameter. In Section~\ref{sec:sync} we compare the two quadratic units by applying the preceding
arguments a second time, now with the logarithm of the larger trace
as scale. This gives fixed powers of the units which agree.
Moving backwards by these powers produces a smaller repeated maximum
at the same coefficient.

\section{Descent and finite words}\label{sec:descent}
Put $c=n(k+1)$ and $\mu=n+k-1$. In this section $k\ge1$. We retain labels
on the coordinates. A root exchange replaces a coordinate by the other
root of \eqref{eq:main}, with the remaining coordinates fixed.

\begin{lem}\label{lem:descent}
Each solution other than $\mathbf 1=(1,\ldots,1)$ has a unique largest
coordinate $X$. If the other entries have product $P$ and maximum $b$, then
\begin{equation}\label{eq:growth}
 \mu P\le X\le cP,\qquad X\le cb^2 .
\end{equation}
Exchanging $X$ decreases the maximum. Every other exchange increases it.
The gcd of any three coordinates is one.
\end{lem}
\begin{proof}
With the other entries $z_i$ fixed, the monic quadratic is
\[
 F(t)=t^2-P\left(c-k\sum_i z_i^{-1}\right)t+\sum_i z_i^2+kP.
\]
The two roots are positive integers if one is, by their sum and product.
Since $\sum_i z_i^{-1}\le n-2+1/b$,
\[
 F(b)\le nb^2+kP\big(1+b(n-2)+1\big)-cPb
       =nb^2(1-P/b)+2kP(1-b).
\]
For $b>1$ this is negative. For $b=1$ the roots are $1,\mu$.
Thus the other root $w$ satisfies $w\le b<X$. For an exchange of any
smaller entry the root product exceeds $X^2$, so the new entry exceeds $X$.
The root sum lies between $(n+k)P$ and $cP$. Since $w\le P$, this proves
the first two bounds. If the preceding solution is $\mathbf1$,
then $b=(P/b)w=1$. Otherwise the bound just proved for that solution
gives $b\ge\mu(P/b)w$. In both cases $P\le b^2$.

Descent terminates at $\mathbf 1$ by strict decrease. If a prime divides
two retained entries, it divides every term of the root sum. Hence divisibility
of a third entry by that prime is unchanged by exchanging it. A common
prime of three entries would persist down to $\mathbf 1$.
\end{proof}

In an ascending sequence each new entry is the unique maximum.
Consequently the entries greater than one are distinct. Each is at least
$\mu$ times the product of the smaller entries still present, since they
were present at its birth. An ascending word starting at $\mathbf1$ is
a sequence of labels with no equal consecutive labels. Number the labels
in order of first occurrence. This gives a canonical word. Descent
recovers it from the multiset of the solution, since the only choices
among equal entries on ascent concern unused ones.

\begin{lem}\label{lem:WJ}
For fixed $n,k$ a solution is determined up to permutation by
$W=\prod_i x_i$ and $J=\sum_i1/x_i$.
\end{lem}
\begin{proof}
If two solutions have these invariants and also the same maximum, the
other roots for the maxima agree by the root sum. Exchanging both gives
equal new products and reciprocal sums. Distinct multisets remain distinct,
since one has replaced the same entry by the same number. Thus a failure
of the assertion yields, after descending, maxima $X>Y$. The second
solution cannot be $\mathbf1$ since $W$ is common. Write it as
$(Y,t,b_1,\ldots,b_{n-2})$ with second largest entry $t$, and put
$p=\prod b_i$, $U=W/X$. Then $Y\ge\mu pt$ and $U/Y=pt/X<1/\mu$.
By \eqref{eq:main} the sums of squares agree, so
$X^2-Y^2\le(n-1)t^2$. The number
\[
 N_0=pU\left(J-\frac1X-\sum_i\frac1{b_i}\right)
\]
is integral since $U(J-1/X)$ is integral in the first solution.
Substituting $J$ from the second and $XU=Ytp$ gives
\[
 0<p^2-N_0=(1-Y/X)p(p-U/Y)
 <\frac{(n-1)p^2t^2}{2Y^2}\le\frac{n-1}{2\mu^2}<1 ,
\]
a contradiction.
\end{proof}

\subsection{Recovering a word from a polynomial}
\begin{prop}\label{prop:finite}
For fixed $n$ the largest entry, considered as a polynomial in $k$,
determines the canonical word.
\end{prop}
\begin{proof}
Use an indeterminate $K_1$ for $k$ and a real parameter $0\le u\le1$.
At the $j$th step let $s_j$ be the number of labels used through this step,
let $U_j$ be the old entry, and let $Y$ run over the other used entries.
Form the polynomials successively by
\[
 X_j=(n+s_jK_1)\prod Y
 -u\left(K_1\sum_Y\prod_{W\ne Y} W+U_j\right).
\]
The product omits a labelled occurrence. At $u=1$ this is the root
exchange, since all unused entries are one. We have $X_1=n+K_1-u$.
For each subsequent step the preceding entry is retained. Thus the degrees
$D_j=1+\sum_Y\deg Y$ strictly increase, and the leading coefficients are
independent of $u$. Write $D$ for the final degree. The empty word is
recognized by $D=0$. We henceforth consider a nonempty word.

Give the last entry weight one and the other entries weight zero. Reading
the word backwards, record the weight $t_j$ on $X_j$, set the weight of
its label to zero and add $t_j$ to each other used label. Remove the label
if this was its first occurrence. Every $t_j$ is positive since the preceding
entry is retained. With $m_s=\sum_{j:s_j=s}t_j$, substitution at $u=0$ gives
\begin{equation}\label{eq:stage}
 X_{\rm end}\big|_{u=0}=\prod_{s=1}^n(n+sK_1)^{m_s},\qquad
 \sum_s m_s=D,\qquad \sum_s(s-2)m_s=-1 .
\end{equation}
The last formula adds the changes in total weight, from one to zero.

Given the $m_s$, start with zero weights and read forwards. Begin each nonempty
stage $s$ by introducing the next label with weight zero and set
$R_s=m_s$. For the current label $i$ and weights $f_j$ immediately before
the step, the recorded weight is
\[
 t=\min\big(\{R_s\}\cup\{f_j:j\ne i,\ j\text{ used}\}\big).
\]
Each retained weight contains $t$. If there is another step in the stage,
its label has weight exactly $t$ since it was cleared in the backward
reading, and every other retained label has also received a positive
contribution from that next step. If this is the last step of the stage,
$R_s=t$. Set $f_i=t$, subtract $t$ from the other used weights and from
$R_s$. When $R_s>0$ the unique zero weight identifies the next label.
This determines the word.

It remains to read $m_s$ from the polynomial at $u=1$. Put
$Q_u(z)=z^D X_{\rm end}|_{K_1=-n/z}$. Its degree is $D$ since at $K_1=0$
the first entry is at least $n-1$ and each later one is at least $n-1$
times the preceding one. Indeed all factors are at least one and the old
entry is at most the preceding one.

For an integer $6\le q\le n$ consider the line $\Re z=q-1/2$.
Here $|K_1|\le 2n/11$ and $|X_1|\ge9n/11-1\ge43/11>39/10$.
We prove that the modulus grows by a factor greater than three at each
step. Write $X$ for the preceding entry. By induction the sum of reciprocal
moduli of retained used entries is less than
$(10/39)\sum_{a\ge0}3^{-a}=5/13$, and $|U_j|\le |X|/3$. Hence
\[
 \frac{|X_j|}{|X|}\ge
 \left(|n+s_jK_1|-|K_1|\sum_Y\frac1{|Y|}\right)
 \prod_{Y\ne X}|Y|-\frac13 .
\]
For $s_j=2$ the right side is at least $7n/11-10n/143-1/3$.
This equals $1315/429>3$ at $n=6$.
For $s_j=3,4$ the bracket is at least $(3-10/13)n/11$ and there
is another factor of modulus greater than $39/10$. For $s_j\ge5$,
putting $d_0=|z-s_j|\ge1/2$, the bracket is at least
\[
 n\frac{d_0-5/13}{s_j+d_0}\ge
 n\frac{1/2-5/13}{s_j+1/2}\ge\frac{15}{143}.
\]
There are at least three other factors, so the lower bound is at least
$(15/143)(39/10)^3-1/3>3$. This proves the claim for all $u$.

The number of roots on either side of the line, counted with multiplicity,
is constant in $u$. Here are details. A nonconstant complex polynomial
attains minimum modulus on a sufficiently large closed disc, since it
grows at infinity. A nonzero minimum would, after translation and division
by the value, give $1+az^j+O(z^{j+1})$ with $a\ne0$ and $j\ge1$.
Taking $az^j$ negative real and small contradicts minimality. Division
therefore gives a factorization into linear factors. Before normalization each coefficient of $Q_u$ is a polynomial
in $u$ bounded on $[0,1]$ by the sum of the absolute values of its
coefficients. The leading coefficient is at least $n-1$ by the bound
at $K_1=0$. Thus after division by it the coefficients remain bounded. If their
moduli are at most $B_0$, every root has modulus at most $1+B_0$ by
summing a geometric progression. Along any convergent sequence of
parameters one can thus pass to a subsequence on which all $D$ roots
converge, by successively bisecting bounded real and imaginary intervals.
The product of the limiting factors gives the limiting polynomial.
Since it has no root on the line, the count is locally constant.
If two parameters gave different counts, repeated bisection would give
nested intervals with different counts at their endpoints, contradicting
local constancy at the common limit.

Now $Q_0=n^D\prod_s(z-s)^{m_s}$. The counts to the right give
$\sum_{s\ge q}m_s$ and hence all $m_s$ for $s\ge6$.
After removing these contributions from the leading coefficient in $K_1$,
$\prod_s s^{m_s}$, its exponents at $3,5,2$ give
$m_3,m_5,m_2+2m_4$, respectively. Set missing stages equal to zero.
For two possible records their differences satisfy
$\delta_3=\delta_5=0$, $\delta_2=-2\delta_4$,
$\delta_1=2\delta_4$ by the last equation of \eqref{eq:stage},
and $\delta_1+\delta_2+\delta_4=0$ by degree.
Hence all differences vanish.
\end{proof}

\section{Heights and descent with positive weights}\label{sec:scale}

\subsection{The scale}
Throughout the proof we keep $n$ fixed and take sequences of solutions
with $k_i\to\infty$. Write $H_i$ for their maxima. A scale is a sequence
of positive real numbers $L_i\to\infty$ such that $\log(k_i+2)=o(L_i)$
and $\log H_i/L_i$ is bounded above and bounded away from zero.
Our first scale will be $L_i=\log H_i$.

Fix a nonprincipal ultrafilter $\mathcal U$ on the positive integers.
Using choice, well-order the subsets of the positive integers. Starting with the cofinite
sets, adjoin each set or its complement so that every finite intersection
remains infinite. If neither choice worked, intersecting the two finite
witnesses would contradict the preceding property. At limit steps take
unions. Since every pair of complements is decided, the resulting family
is closed under supersets and finite intersections. In particular a finite
partition has exactly one part in $\mathcal U$.
Throughout, statements on sequences and bounds on representatives are
understood on a set in $\mathcal U$. Identify sequences agreeing on such
a set. For rational sequences this gives a field, since a nonzero element
has a reciprocal where it does not vanish, and a total order by comparison
of representatives. We call classes of integer sequences integers.
Bounded real sequences have a unique limit along $\mathcal U$ by
successive bisection of a closed interval. We write $u_i=o(L_i)$ if
$\{i:|u_i|<\epsilon L_i\}\in\mathcal U$ for each $\epsilon>0$.
The set may depend on $\epsilon$. Write $H,k,L$ for the classes of
$(H_i),(k_i),(L_i)$, respectively, using real sequences for the scale.
We use the same convention for coordinates. The bounds on a scale and
all subsequent limits may equivalently be taken along $\mathcal U$.
For each class we fix representatives once and for all, choosing integer
representatives for integer classes.

Use $h(a/b)=\log\max(|a|,b)$ in lowest terms with $b>0$, and define
\[
 \mathcal H=\{u:h(u_i)=O(L_i)\},\qquad
 K=\{u:h(u_i)=o(L_i)\},\qquad
 R=\{u\in\mathcal H:\log\operatorname{den}(u_i)=o(L_i)\}.
\]
Here $\operatorname{den}$ denotes the positive reduced denominator.
Cross multiplication bounds the height of a sum or product by the sum
of the heights plus $\log2$, and inversion preserves height. Thus
$\mathcal H$ and $K$ are fields and $R$ is a ring with fraction field
$\mathcal H$. Indeed, the numerator and denominator of a reduced
representative of an element of $\mathcal H$ are integers of height
$O(L_i)$. For $u\in\mathcal H$ let $\widehat h(u)=\lim_{\mathcal U}h(u_i)/L_i$.
For $u\ne0$ put
\[
 w(u)=\lim_{\mathcal U}\frac{\log|u_i|}{L_i},\qquad w(0)=-\infty .
\]
The weight is additive under multiplication, and the weight of a sum
is at most the larger weight, with equality for unequal weights.
The inequality $|\log |u_i||\le h(u_i)$ gives $w(u)=0$ for $u\in K^\times$.
For $u\in R\setminus\{0\}$ write $u_i=a_i/b_i$ in lowest terms. Then
\[
 h(u_i)-\log|u_i|=\log b_i+\log\max(1,b_i/|a_i|)\in[0,2\log b_i].
\]
Thus $w(u)=\widehat h(u)\ge0$, with equality precisely on $K^\times$. In particular these are exactly
the units of $R$.

For later use, $K$ is relatively algebraically closed in $\mathcal H$.
Clear all denominators in an algebraic relation for a nonzero element,
with nonzero constant and leading terms. In lowest terms its numerator
divides the constant term and its denominator divides the leading term,
by substitution and coprimality. Both thus have height $o(L_i)$.
The same denominator argument on a monic relation over $R$ gives integral
closedness of $R$, since clearing denominators gives a leading coefficient
of height $o(L_i)$. Every finitely generated ideal of $R$ is principal.
Clear a common denominator of height $o(L_i)$ and take the gcd of the
resulting integers at each index. For two inputs $a,b$ with gcd $g$,
the Euclidean algorithm gives $ua+vb=g$. For $b\ne0$ reduce $u$ modulo
$|b|/g$ and then $|v|\le1+|a|/g$ for $g>0$. The zero cases are immediate.
Thus the coefficients have height $O(L_i)$ and are in $R$. Induction
handles a finite list.

We may adjoin finitely many real square roots of positive elements of
$K$ inside the field of real sequences. Nonzero elements of this
extension of $\mathcal H$ and their reciprocals have absolute value at
most $\exp(O(L_i))$. Indeed for an algebraic equation divide by the
leading coefficient, apply the geometric bound for roots used above,
and reverse the equation for the reciprocal. Hence $w$ extends by
the same limit. Nonzero elements algebraic over $K$ have weight zero,
since otherwise an equation over $K$ would have a unique highest term.

For use below we recall the exchange argument for transcendence bases.
A maximal algebraically independent subset of a finite generating set
is a transcendence basis, since each remaining generator is algebraic
over it. If $t$ is a finite basis and $x$ is transcendental over the
ground field, choose a minimal subset of $t$ over which $x$ is algebraic.
In a relation after clearing denominators, each variable of that subset
occurs, and regarding the relation as a polynomial in one such variable
$t_i$ gives a nonzero equation for $t_i$ over the others and $x$, by
minimality. The element $x$ is transcendental over the field of all the
other basis elements, since otherwise $t_i$ would be algebraic over them.
Thus $x$ may replace $t_i$. Repeating over the field of the elements
already inserted shows that every independent set extends to a basis
and that all bases have the same size, the transcendence degree.
Here algebraicity is transitive since adjoining the finitely many
coefficients of an algebraic equation and then a root multiplies
finite dimensions, as is seen by taking products of basis elements.

\subsection{The stable coordinates}
Apply descent to the sequence of solutions. At each fixed finite depth
we may fix the label of the largest entry by a finite partition. By
\eqref{eq:growth} its weight stays positive, since descending reduces
it by at most a factor of two. That weight equals the sum of the other
weights. A zero-weight entry is never exchanged on further descent.
There is a first finite depth from which the number of positive weights
is constant, since this number decreases only finitely many times.
For each fixed depth we have used only a finite intersection of sets in $\mathcal U$.
Call the tuple there the cut. We call the positive-weight coordinates
active, and the remaining multiset $S$ frozen at the cut. The return
word from the cut to the original tuple is empty or begins by exchanging
a frozen coordinate. Indeed, when the cut occurs at positive depth,
the last descending exchange made an active coordinate frozen.
We fix the labels of the return word on a set in $\mathcal U$.

Write $x_0,\ldots,x_r$ for the active entries with $x_0$ largest, so
$r\ge1$. For the frozen multiset $S$ put
\begin{equation}\label{eq:ABC}
 P_S=\prod_{f\in S} f,\quad J_S=\sum_{f\in S}1/f,\quad
 A=P_S(c-kJ_S),\qquad B=kP_S,\qquad C=\sum_{f\in S} f^2 .
\end{equation}
Empty products are one and empty sums zero. These coefficients lie in
$K$ and $A\ge(n+(r+1)k)P_S$. The active equation is
\begin{equation}\label{eq:active}
 f(x)=\sum_{i=0}^r x_i^2+C-A\prod_{i=0}^r x_i+
 B\sum_{i=0}^r\prod_{j\ne i}x_j=0.
\end{equation}
Put $E=K(x_0,\ldots,x_r)$ and $\mathcal A=K[x_0,\ldots,x_r]$.
Every return word gives its final maximum as a polynomial in $\mathcal A$
by the root sum.

\begin{lem}\label{lem:stable}
The nonmaximum weights $\ell_i=w(x_i)$, $1\le i\le r$, are linearly
independent over $\Q$. If $r\ge2$, each position of the nonmaximum
weight vector is updated infinitely often and all weights tend to zero.
The field $E$ has transcendence degree $r$ over $K$.
\end{lem}
\begin{proof}
For $r=1$, the nonmaximum weight is positive. The corresponding
entry is transcendental over $K$ since every nonzero element algebraic
over $K$ has weight zero. The other entry satisfies a monic quadratic.
For $r\ge2$ put the new root in the position of the old second largest
entry, which becomes the new maximum. If this was position $j$, then
$\ell_j$ changes to $\ell_j-\sum_{a\ne j}\ell_a$ by the weight equality
at the next tuple. All weights remain positive. A position never updated
after some step would decrease the sum at every later step by at least
its fixed value. Hence each recurs infinitely often. Every position
has limit zero since a positive limit would give the same contradiction
at the updates of another position.

Suppose $h\cdot\ell=0$ for a nonzero integer vector $h$.
The new relation has $h'_j=h_j$ and $h'_a=h_a+h_j$ for $a\ne j$.
It stays nonzero and has both signs. This operation replaces $h_j$
by zero and then translates every entry by $h_j$. The range of the
entries is a nonincreasing positive integer and eventually stabilizes.
Thereafter zero is strictly interior before the translation, so updating
an extremal position removes it from that extremum and creates no new
extremal position. All positions recur, a contradiction.
Monomials in $x_1,\ldots,x_r$ have distinct weights, so the entries
are algebraically independent. The remaining entry is quadratic over
their field. Every root exchange is polynomial and involutive, so the
same field and ring are generated at each deeper tuple.
\end{proof}

\section{Short derivations}\label{sec:arithmetic}

\subsection{The arithmetic estimate}
We use the following specialization of the arithmetic Jacobian inequality
in the OpenAI Lean development. Let $E_0$ be a subfield of
$\mathcal H$ finitely generated over $\Q$. Choose a basis of the space
of differentials $\Omega_{E_0/\Q}$, of dimension $e$. This is the
$E_0$-space on the symbols $da$ for $a\in E_0$, subject to
$d(a+b)=da+db$, $d(ab)=a\,db+b\,da$ and $dq=0$ for $q\in\Q$. Take a finite nonempty
family of $e$-tuples $(f_{\alpha j})_{1\le j\le e}$ in $E_0^\times$.
Write $J_\alpha$ for the determinant of the rows $df_{\alpha j}/f_{\alpha j}$
in this basis and suppose every $J_\alpha$ is nonzero.
For each $\epsilon>0$, on a set of indices in $\mathcal U$,
\begin{equation}\label{eq:jac}
 \log\max_\alpha |J_{\alpha,i}|
 +\sum_p\log\max_\alpha\left(
 |J_{\alpha,i}|_p\,p^{-\mathbf1_{\{\exists j:\,|f_{\alpha j,i}|_p\ne1\}}}\right)
 \le \epsilon L_i .
\end{equation}
Here $i$ denotes evaluation by representatives. We use the ordinary
absolute value at infinity. For $a\in\Q^\times$, let $\ord_p(a)$ be
the exponent of $p$ in its numerator minus that in its denominator,
and put $|a|_p=p^{-\ord_p(a)}$, $|0|_p=0$.

The Lean declaration and its proof term can be written as follows.
\begin{center}
\begin{minipage}{.91\linewidth}
\small
\begin{verbatim}
open OAI.NumberTheory.Vojta.Geometry in
example : ArithmeticJacobian.BoundedDegreeJacobianBound :=
  ArithmeticJacobian.boundedDegreeJacobianBound
    dlogIsometry
    (arithLimitTheorem (Boundary.rational Jacobian.integerJacobianBound))
    (tensorBound InvariantTheory.tensorPrinciple dlogIsometry)
\end{verbatim}
\end{minipage}
\end{center}
The specification is in \href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Vojta/Geometry/ArithmeticJacobian/HeightCriterion.lean\#L41-L74}{\texttt{ArithmeticJacobian/HeightCriterion.lean}, lines 41--74}. Its input consists of a characteristic zero field essentially
of finite type over $\Q$, target number fields of uniformly bounded
degree, and evaluations respecting $0,1$ and each individual addition
and multiplication on a set in the ultrafilter. The bound for the
height of an evaluated element may depend on the element. At a finite
place of residue characteristic $p$ and ramification index $e_v$, the
cost is $\log(p)/e_v$ if any entry of the selected tuple is a nonunit,
and zero otherwise. The archimedean cost is zero. Each local difference
between the logarithm and the cost has weight the local degree divided
by the global degree. The extra term on the right is the logarithm of
the absolute discriminant divided by the global degree.
The three arguments are assembled in \texttt{RationalReduction.lean},
lines 26--32, and \texttt{TruncatedBound.lean}, lines 17--18.

To specialize this bound, choose the fixed representatives of each
element of $E_0$ as its evaluations in the rational target fields. A finitely generated field is a localization
of the algebra generated by its field generators. Representatives satisfy
\texttt{IsEval} since each addition or multiplication identity holds on a
set in $\mathcal U$. For each fixed element of $E_0$ its height is at most
a constant times $L_i$ there. The target fields are all $\Q$, of degree
and discriminant one. At a finite place the residue degree and ramification
index are one. The local weights are all one, and for a coprime pair
$(a,b)$ the maximum of the two absolute values at every finite place
is one. Equivalently the finite places contribute $\log b$ to the
height of $(1,a/b)$ and the real place contributes $\log\max(1,|a/b|)$.
This gives the height $h(a/b)$ of Section~\ref{sec:scale}.
The inequality holds for all choices of a tuple at each place after the
index $i$ is chosen. Choosing a maximizer separately at each place gives
\eqref{eq:jac}. Only finitely many terms at each such index are nonzero.

\subsection{A finite list of functions}
In this section $E/K$ may be any finitely generated subextension of $\mathcal H/K$ of
transcendence degree $d>0$. Include a transcendence basis
$t_1,\ldots,t_d$ in a finite list $z_1,\ldots,z_m\in E^\times$.
A $K$-derivation into a field containing $E$ is an additive map
$D$ vanishing on $K$ and satisfying $D(ab)=aDb+bDa$.
The rule applied to $aa^{-1}=1$ gives $D(a^{-1})=-a^{-2}Da$ for $a\ne0$.
The partial derivations in the $t_b$ fixing $K$ extend uniquely to $E$.
Indeed, for a simple algebraic adjunction with minimal polynomial $P$,
\[
 D a=-\frac{(DP)(a)}{P'(a)} .
\]
Here $DP$ differentiates the coefficients. The denominator is nonzero
by irreducibility in characteristic zero. This rule annihilates every
multiple of $P$ after substitution, so it defines a derivation on the
quotient. Applying the rule successively proves the assertion and shows
that the $dt_b$ span the differentials. Evaluation on the partial
derivations proves independence.

Write $r_j=(\partial_{t_b}z_j/z_j)_{b=1}^d$. For each $z_j$ choose
a separable equation over $K(t)$, clear denominators and adjoin all
the coefficients in $K$ to $\Q$ to obtain $K_0$. For any finite set of
additional relations include their coefficients as well. If $s$ is a
transcendence basis of $K_0/\Q$, then $(s,t)$ is a transcendence basis of
$E_0=K_0(z_1,\ldots,z_m)$ over $\Q$. In the basis $(ds_a/s_a,dt_b)$
the last $d$ entries of $dz_j/z_j$ are $r_j$, by the same extension
formula. For every invertible matrix $B_I$ of $d$ rows $r_j$, use
the tuple $(s,z_j:j\in I)$ in \eqref{eq:jac}. Its determinant is
$J_I=\det B_I$, by the identity block contributed by $s$. The rows for
$t$ ensure that there is at least one such $I$.

Intersect finitely many sets in $\mathcal U$ so that the representatives
satisfy the displayed identities, all differential and basis change
formulas used for this list, and the correct zero or nonzero status of
every minor, including the singular row selections. At one such index
suppress $i$. For $v=\infty$ or a prime $p$, put
\[
 M_v=\max_I|J_I|_v,\qquad
 U_p=\max_{I:\,|z_j|_p=1\ (j\in I)} |J_I|_p
\]
with empty maximum zero. Removing $s$ from the penalty costs at most
$2\sum_a h(s_a)=o(L_i)$, since the product of primes dividing a numerator
or denominator is at most its absolute value. Thus for every $\epsilon>0$,
using $\epsilon/2$ first, we have
\begin{equation}\label{eq:lattice}
 M_\infty\prod_p\max\{U_p,M_p/p\}\le\exp(\epsilon L_i)
\end{equation}
on a set in $\mathcal U$. Indeed, if a maximizing determinant at $p$
uses only units among the selected $z_j$, then $U_p=M_p$. Otherwise
the best penalized determinant has absolute value $M_p/p$, and the
best unpenalized one has absolute value $U_p$.

\subsection{Local lattices}
Let $O_p=\Z_{(p)}$, the ring of rationals with denominator prime to $p$.
Choose $B$ attaining $M_p$. The entries of all rows $r_jB^{-1}$ belong to $O_p$
by the determinant formula for the coordinates.
Indeed, replacing row $i$ of $B$ by $v=(vB^{-1})B$ and expanding in
that row gives $(vB^{-1})_i\det B$, since a repeated row contributes
zero. Transposing gives the column formula. If $U_p=M_p$, put $\Lambda_p=B^{-1}O_p^d$.
Otherwise the rows with $|z_j|_p=1$ after this change of basis have rank
less than $d$ modulo $p$. Indeed an invertible reduction would give a
determinant attaining $M_p$ among them. Lift a nonzero common null vector
to $v\in\Z^d$ and put
\[
 \Lambda_p=B^{-1}(O_p^d+O_p v/p).
\]
A unit coordinate of $v$ allows us to complete $v$ to a basis by standard
vectors. Dividing it by $p$ multiplies the $p$-adic absolute determinant
by $p$. Since $U_p<M_p$ implies $U_p\le M_p/p$, in both cases a basis
matrix $C_p$ satisfies
\[
 |\det C_p|_p^{-1}=\max\{U_p,M_p/p\}.
\]
For columns $u_b\in\Lambda_p$, the matrix $(r_j u_b)$ is integral plus
$p^{-1}$ times an integral matrix of rank at most one. The rows with
$|z_j|_p=1$ are integral. In each minor, terms using two columns of the
second matrix vanish. Thus each minor has at most a simple pole.
After multiplying row $j$ by $z_j$, a row with integral $z_j$ is integral,
a denominator $q$ is cleared by $q^2$, and every two-row minor for
integers $z_j,z_l$ is divisible locally by their gcd. Indeed,
if both orders are positive, their sum minus one is at least their minimum.
If $p^a$ exactly divides the reduced denominator of $z_j$, $a>0$, then
$\ord_p(z_jr_j u_b)\ge-a-1\ge-2a$. A zero element can be removed from
the list and its zero derivative row inserted afterwards.

\subsection{The real lattice}
Outside finitely many primes $\Lambda_p=O_p^d$. Choose $a\in\Z_{>0}$
so that $aO_p^d\subseteq\Lambda_p\subseteq a^{-1}O_p^d$ for all $p$.
The intersection $\Lambda$ in $\Q^d$ satisfies
$a^2\Z^d\subseteq a\Lambda\subseteq\Z^d$. Modulo $a^2$, each prime power
component of $a\Lambda$ can be prescribed independently in the reduction
of $a\Lambda_p$. Indeed for two coprime moduli a Bezout identity supplies
coefficients equal to one modulo one and zero modulo the other, and one
iterates. Thus $\Lambda$ spans $\Lambda_p$ over $O_p$. A basis of $a\Lambda$
is obtained by choosing a vector with the least positive first coordinate,
subtracting multiples to kill that coordinate, and repeating in the kernel.
If $C_0$ is a basis matrix of $\Lambda$, factoring its rational determinant
gives $|\det C_0|=\prod_p|\det C_p|_p^{-1}$.

Choose $B_\infty$ attaining $M_\infty$. The real lattice $B_\infty\Lambda$
has covolume $V\le\exp(\epsilon L_i)$ by \eqref{eq:lattice}.
Choose successively a shortest vector $w_b$ outside the real span of the
preceding ones. A bounded region contains finitely many lattice points,
as is seen in lattice coordinates. The lengths $a_b$ are nondecreasing.
Choose orthonormal coordinates adapted to the successive spans.
No difference of two points of the open box $|x_b|<a_b/(2\sqrt d)$ is
a nonzero lattice vector. If its last nonzero coordinate were the $b$th,
its length would be less than $a_b$ and it would lie outside the preceding
span. Partitioning the box by translates of a half-open fundamental
parallelepiped and translating the pieces into it gives
$\prod_b a_b\le d^{d/2} V$.
The entries of $r_jB_\infty^{-1}$ have modulus at most one. Consequently
the independent columns $u_b=B_\infty^{-1}w_b$ give
\begin{equation}\label{eq:length}
 D_bz_j=z_j r_j u_b,\qquad |D_bz_j|\le e^{\gamma_b}|z_j|,
 \qquad \gamma_b=\log(\sqrt d\,a_b),\qquad
 \sum_b\gamma_b\le\epsilon L_i+d\log d .
\end{equation}
The notation on the left denotes rational values at this index. They
satisfy the prescribed differentiated relations and the divisibilities
at every prime. The columns on $t$ are precisely the $u_b$.

\subsection{Passage to derivations}
A $K$-derivation $D:E\to\mathcal H$ is called short if
\[
 D(E\cap R)\subset R,\qquad w(Dz)\le w(z)\quad(z\in E).
\]
Write $\mathcal S(E)$ for their $K$-space. We say that $E$ has small
bases if for each $j\ge1$ it has a transcendence basis $t^{(j)}$ over
$K$ contained in $R$ with weights at most $1/j$.

\begin{prop}\label{prop:short}
If $E$ has small bases, $\dim_K\mathcal S(E)=d$ and a basis remains
independent over $\mathcal H$. For two such fields one contained in the
other, restriction is onto. For any given finite list of integers in $E$
one may choose a basis whose values there are integers and whose two-row
minors there are divisible by the gcd of the two entries.

If $d=1$, for each finite list there is a nonzero $K$-derivation to
$\mathcal H$ satisfying both shortness conditions on the list, even
without small bases.
\end{prop}

\begin{proof}
At each stage take the finite intersection specified above, using
the same representatives for entries already present. For every chosen
column $u_b$ at index $i$, the denominator of $D_bz$ divides the square
of the denominator of $z$. In particular, by \eqref{eq:length},
\[
 h(D_bz)\le 2\log\operatorname{den}(z)+h(z)+\max(0,\gamma_b)
\]
at that index. Here we used $h(y)=\log\operatorname{den}(y)+\log\max(1,|y|)$.

For $d=1$ include a transcendence basis and use \eqref{eq:length} with
$\epsilon\to0$ along $\mathcal U$.
More precisely, take decreasing sets on which the construction with
$\epsilon=1/j$ works, intersecting the first $j$ sets and $\{i\ge j\}$.
At index $i$ use the largest available $j\le i$, with arbitrary values
outside the first set. This $j$ tends to infinity along $\mathcal U$.
The column on the basis is nonzero, of bounded normalized height by
the absolute value and denominator bounds. It defines a derivation on
$E$ by separability, and its values on the list agree with those constructed,
by the differentiated equations.

For small bases keep the original basis $t$ and the finite list, and include
$t^{(1)},\ldots,t^{(j)}$ at stage $j$. Include the nonvanishing determinants
for the changes of differential basis, which are invertible by the extension
formula. Every column has a nonzero value on $t^{(j)}$. At a fixed stage,
on a set in $\mathcal U$ each of these arguments has absolute value at most
$\exp(2L_i/j)$ and denominator at most $\exp(L_i/j)$. Its nonzero derivative
has modulus at least $\exp(-2L_i/j)$. Thus every $\gamma_b\ge-4L_i/j$.
Taking $\epsilon=1/j$ gives $\gamma_b\le(4d+1)L_i/j$ after restricting
the set further so that $d\log d\le L_i/j$.
Apply the preceding diagonal choice with these conditions
included. For each fixed entry the corresponding derivative has height
$O(L_i)$ by the denominator bound, and the specified shortness conditions
hold. More explicitly, the columns on $t$ define
$D_b=\sum_a(u_b)_a\partial_{t_a}$ with coefficients in $\mathcal H$.
For each entry eventually present, the identity
$D_bz=z\sum_a(\partial_{t_a}z/z)(u_b)_a$ holds on a set in $\mathcal U$
by the finite intersections above. Thus the integer and gcd conditions
hold on the prescribed integer list. The determinant on $t$ is nonzero.
Hence the columns give independent
derivations with the stated properties on all the test bases and on the list.

If another derivation satisfies these two conditions on every test basis,
express it in the columns over $\mathcal H$. In the $j$th basis the
coefficients are ratios of determinants in $R$ of weights at most $d/j$.
Clearing their denominators of height $o(L_i)$ bounds the normalized height
of each ratio by $2d/j$ in the limit. This holds for all $j$, so the
coefficients belong to $K$. Repeating the construction with any further
entry therefore gives a basis related by an invertible matrix over $K$.
Taking the same test bases and adjoining one arbitrary entry at a time
proves shortness of the original columns everywhere, since linear
combinations over $K$ preserve the weight bound and membership
in $R$. The integer and gcd conditions were imposed on the original list. This also proves the assertion
about the dimension. For restriction extend a transcendence basis of the
smaller field to one of the larger. The evaluation matrix on the smaller
basis has full row rank over $\mathcal H$. Expressing the restrictions
in a short basis gives a matrix over $K$ of the same rank, as required.
\end{proof}

Small bases persist in finite algebraic extensions in $\mathcal H$.
For a compositum of two fields with small bases take a maximal independent
subset of the union of their respective small bases.

\section{Degrees on the generic conics}\label{sec:divisors}

Assume $r\ge2$. By Lemma~\ref{lem:stable} the nonmaximum coordinates
in sufficiently deep tuples give small bases of $E$. In particular
Proposition~\ref{prop:short} applies. A \emph{chart} is a tuple of active
coordinates obtained by finitely many root exchanges. Each exchange
preserves the polynomial $f$ in \eqref{eq:active} and is its own inverse. Thus every chart
generates $\mathcal A$ over $K$. Depth counts steps of descent from the cut.
In any chart, using its own coordinates, put
\[
 f_i=\frac{\partial f}{\partial x_i},\qquad
 \theta_{ij}=f_i\partial_j-f_j\partial_i,\qquad
 \partial_j=\frac{\partial}{\partial x_j}.
\]
The operators $\theta_{ij}$ kill $f$. The next computation shows that
$(f)$ is the full ideal of relations, so these operators act on $\mathcal A$.

\subsection{Quadratic projections}
In the initial chart at the cut write $X=(x_1,\ldots,x_r)$ and
\[
 U_0=A\prod_{i=1}^r x_i-B\sum_{i=1}^r\prod_{\substack{1\le j\le r\\j\ne i}}x_j,\qquad
 Q=\sum_{i=1}^r x_i^2+B\prod_{i=1}^r x_i+C,\qquad
 \Delta_0=U_0^2-4Q .
\]
The weights $\ell_i=w(x_i)$ for $i>0$ are linearly independent over $\Q$. Distinct monomials in $X$ thus have distinct weights, and $X$ is algebraically independent over $K$.

For any two coordinates $u,v$ in a chart let $z$ be the tuple of the others. Set
\[
 P=\prod_a z_a,\quad U=AP-B\sum_a\prod_{b\ne a}z_b,\quad
 V=BP,\quad T=C+\sum_a z_a^2.
\]
The equation reads
\begin{equation}\label{eq:genericpair}
 u^2+v^2-Uuv+V(u+v)+T=0 .
\end{equation}
Taking $u=x_0$ and successively $v=x_j$ for $j>0$, we obtain
\[
 \Delta_0=(U^2-4)v^2-2V(U+2)v+V^2-4T,\qquad
 \operatorname{disc}_v\Delta_0=16(U+2)\big((U-2)T+V^2\big).
\]
Both the leading coefficient and the discriminant are nonzero. Indeed, taking all $z_a$ equal and sufficiently large in the ordered field $K$ gives $U>2$ and $T>0$. A repeated irreducible factor of $\Delta_0$ would have positive degree in some $x_j$, contradicting separability in that variable. In particular $\Delta_0$ is squarefree and nonconstant, hence a nonsquare in $K(X)$. It follows that $f$ generates all polynomial relations, by division by the monic quadratic in $x_0$. With $\xi=2x_0-U_0$ we have
\begin{equation}\label{eq:quadbase}
 \mathcal A=K[X]\oplus K[X]\xi,\qquad \xi^2=\Delta_0 .
\end{equation}
These assertions hold with any coordinate in the role of $x_0$, since the relation is symmetric.

We recall the elementary ring arguments used here. A polynomial ring over a field in finitely many variables has unique factorization by induction on the variables. Over a factorial domain the product of two primitive polynomials is primitive, as reduction modulo each prime shows. Taking out contents and clearing denominators therefore lifts existence and uniqueness of factorization from one variable over the fraction field. Such a domain is integrally closed, since the reduced denominator of a root of a monic polynomial divides its leading coefficient. Elements integral over a domain generate, in any finite list, a module-finite algebra by reducing powers. Conversely every element of such an algebra satisfies a monic equation by applying the adjugate identity to a matrix of multiplication on a generating list. These facts give both closure under arithmetic operations and transitivity of integrality. If $a+b\xi\in E$, with $a,b\in K(X)$, is integral over $\mathcal A$, it and its conjugate are integral over $K[X]$. Taking their half-sum and squaring their half-difference gives $a,b^2\Delta_0\in K[X]$. Squarefreeness forces $b\in K[X]$. Thus $\mathcal A$ is integrally closed.

\begin{lem}\label{lem:minors}
For any $K$-basis $D_1,\ldots,D_r$ of $\mathcal S(E)$, the signed maximal minors of $J=(D_j x_i)_{0\le i\le r,\,1\le j\le r}$ are the entries of $a\nabla f$ for some $a\in K^\times$. They generate the unit ideal of $R$. For any maximal ideal $\mathfrak m$ of $R$, writing bars for reduction modulo $\mathfrak m$, we have
\[
 \trdeg_K K(\bar x_0,\ldots,\bar x_r)\ge r-1.
\]
\end{lem}

\begin{proof}
The ideal of $R$ generated by the entries of $\nabla f$ is unchanged under a root exchange by the chain rule and the inverse exchange. More precisely, if $\phi$ is the exchange, then
$\nabla f(x)=(D\phi(x))^t\nabla f(\phi(x))$ and the matrix is invertible
over $R$ by involutivity. A generator of this ideal divides the derivative in the largest coordinate of every descending chart. This derivative is the difference of the two roots. The other root has strictly smaller weight, since after the exchange it is smaller in weight even than the new maximum by Lemma~\ref{lem:stable}. Thus the derivative has weight equal to the maximum weight, which tends to zero. Nonzero elements of $R$ have nonnegative weight. Hence the generator has weight zero and belongs to $K^\times$.

By Proposition~\ref{prop:short}, $J$ has entries in $R$ and rank $r$ over $\mathcal H$. Its signed minors, obtained by deleting row $i$ and multiplying by $(-1)^i$, form a nonzero vector perpendicular to the columns, as does $\nabla f$. Their proportionality factor $a$ belongs to $R$ by the unit ideal assertion for the gradient. In this initial chart the minor omitting row zero has weight at most $\sum_{i>0}\ell_i=w(f_0)$, since $w(D_j x_i)\le \ell_i$ for $i>0$. Thus $a\in K^\times$. In particular $J$ retains rank $r$ modulo $\mathfrak m$.

The field $K$ embeds into $R/\mathfrak m$. Choose a maximal algebraically independent subset of the reduced coordinates, of size $s$. For each remaining coordinate take its minimal polynomial over the field generated by this subset and clear denominators. This gives $r+1-s$ polynomials $G_b$ over $K$ vanishing on $\bar x$. Their gradients there are independent, since the submatrix in the remaining coordinates is diagonal with nonzero entries by separability. For $G_b(x)\ne0$ clear its low denominator by multiplication by an integer in $K^\times$. Apply the finite-list assertion of Proposition~\ref{prop:short} to these integer values, choosing the basis for this list. The gcd of any two belongs to $\mathfrak m$ by the B\'ezout identity in $R$, so all two-row minors of their derivative matrix vanish modulo $\mathfrak m$. The factors used to clear denominators are units killed by the derivations. Rows for $G_b(x)=0$ are zero already. Hence the gradients multiplied on the right by $\bar J$ span a space of dimension at most one. This multiplication on row vectors has kernel of dimension one, whence $r+1-s\le 2$.
\end{proof}

\subsection{Divisors and their degrees}
Write $\Frac$ for the fraction field of a domain. A prime divisor $D$ is a prime ideal $\mathfrak p_D\subset\mathcal A$ with $\trdeg_K K(D)=r-1$, where $K(D)=\Frac(\mathcal A/\mathfrak p_D)$. In a domain of finite transcendence degree over $K$, passage to the quotient by a nonzero prime decreases the transcendence degree by at least one. Indeed, lifts of independent elements of the quotient together with a nonzero element of the kernel are independent. In a putative relation divide out the lowest power of the kernel element and reduce to obtain a contradiction. Consequently Lemma~\ref{lem:minors} implies that $\mathfrak m\cap\mathcal A$ is zero or a prime divisor.

Under \eqref{eq:quadbase} a prime divisor contracts to a prime with residue field of transcendence degree $r-1$, since the extension is finite. This prime is generated by an irreducible polynomial $q\in K[X]$. To see this, take an irreducible factor in the prime of any nonzero element of it and use the strict decrease just proved to exclude strict inclusion. Indeed the quotient by $(q)$ has transcendence degree $r-1$,
as a variable occurring in $q$ is algebraic over the remaining independent
variables. We use localization at a prime to mean inversion of all elements
outside the prime. After localization at $(q)$ on the base, reduction of $\xi^2-\Delta_0$ gives at most two irreducible factors, hence at most two primes above $(q)$. If $q\nmid\Delta_0$, these factors are simple. At a chosen factor all other factors are units, so its lift is a multiple of $q$ by the defining equation. Thus the maximal ideal of $\mathcal A_{\mathfrak p_D}$ is generated by $q$. If $q\mid\Delta_0$, then $\Delta_0/q$ is a unit there and $\xi$ generates the maximal ideal.

These local rings are discrete valuation rings. In fact the ascending chain condition holds for ideals of the polynomial ring, its quotients and its localizations. For the polynomial step over a ring with this condition, take the ideals of coefficients of degree $j$ among polynomials in a given ideal of degree at most $j$. They form an increasing chain by multiplication by the variable. Up through stabilization, choose finite lists of polynomials realizing generators of these coefficient ideals. Successive cancellation of leading terms shows that the lists generate the given ideal. Finite generation of ideals is equivalent to stabilization by taking unions of chains, or by adjoining generators one at a time. Quotients and localizations inherit finite generation by contracting ideals. Thus a nonzero element in the local ring cannot be divisible by arbitrarily high powers of a generator $\pi$ of its maximal ideal, since division by $\pi$ at each step strictly enlarges its principal ideal. The exponent in the resulting expression as a power of $\pi$ times a unit defines the order $\ord_D$, extended to quotients by subtraction.

For $g\in E^\times$ let $\operatorname{div}g=\sum_D\ord_D(g)D$. Only finitely many terms occur. For $g\in\mathcal A\setminus\{0\}$ every contributing $q$ divides the nonzero product of $g$ with its quadratic conjugate, and one then takes differences for fractions. For a nonzero ideal $I\subseteq\mathcal A$ use $D_I=\sum_D\min_{0\ne g\in I}\ord_D(g)D$. The minimum is attained on a generating list, since orders are nonnegative on $\mathcal A$ and the order of a sum is at least the minimum.

In any chart $y$, take distinct labels $i,j$ and let $J_{ij}$ be the subfield of $K(D)$ generated over $K$ by the images of the other coordinates. Put
\[
 d_{ij}(D)=
 \begin{cases}
 \tfrac12[K(D):J_{ij}] &\text{if }\trdeg_K J_{ij}=r-1,\\
 0 &\text{otherwise}.
 \end{cases}
\]
Extend these numbers additively to divisors. Their dependence on the chart is understood.

\subsection{Series with rational exponents}
For a vector $\ell$ with rationally independent entries, give $X^\nu$,
$\nu\in\Q^r$, weight $\ell\cdot\nu$. Allow supports in a finite union of
translates of a monoid
\[
 \Gamma=\Z_{\ge0}g_1+\cdots+\Z_{\ge0}g_b,\qquad
 g_i\in\Q^r,\quad \ell\cdot g_i<0.
\]
The monoid may depend on the series. Above any fixed weight bound there
are only finitely many exponents in the support. Indeed, for each
translate the sum of the multiplicities of the $g_i$ is bounded by the
weight available divided by the smallest weight loss.

\begin{lem}\label{lem:series}
Over an algebraically closed field of characteristic zero the series with
these supports form an algebraically closed field. In one variable, with
weight the negative of the exponent, these are the Laurent series in
fractional powers with a common denominator for each series.
\end{lem}

\begin{proof}
Addition and convolution are defined coefficientwise, using the union
of the lists of generators. The leading terms multiply. For a nonzero
series one can take its leading exponent as the sole initial point.
In fact, for each lower exponent choose a decomposition in one of the
translates. Take its first partial sum of weight strictly below the leading
weight, allowing the translating vector itself as the initial sum.
These initial sums have bounded length. Add their differences from the
leading exponent to the list of generators. The terms below the leading
one are now covered, and weight independence gives uniqueness at the
leading weight. After division by the leading term the geometric series
for the inverse is therefore defined, using the enlarged monoid.

Translate the unknown in a monic polynomial of degree $d\ge2$ to give
$Z^d+\sum_{j=2}^d a_j Z^{d-j}$. Unless all $a_j$ vanish, choose a nonzero
$a_j$ maximizing its leading weight divided by $j$. Let $\nu$ be its
leading exponent divided by $j$. Substitute $X^\nu Z$ and divide by
$X^{d\nu}$. All coefficients now have weight at most zero, and some
coefficient below the leading one has a nonzero constant term. On taking
constant terms the resulting polynomial has at least two distinct roots.
Indeed, a pure $d$th power of a monic linear polynomial with vanishing
coefficient of $Z^{d-1}$ would be $Z^d$.

Factor the reduction as a product $G_0H_0$ of coprime monic polynomials
of positive degrees. Place all coefficient supports in a common monoid
starting at zero, adding the negative-weight initial points as generators.
Process its nonzero exponents in decreasing weight. At each exponent the
corrections $G_1,H_1$ to the two factors solve
\[
 H_0G_1+G_0H_1=W,\qquad
 \deg G_1<\deg G_0,\quad \deg H_1<\deg H_0,\quad \deg W<d ,
\]
where $W$ is the remaining discrepancy at this exponent. Products of
two nonconstant terms use only earlier exponents. The linear map is
injective by coprimality and both spaces have dimension $d$. This lifts
the two factors. Induction on degree gives splitting. The one-variable
description follows by clearing the finitely many denominators of the
generators and initial points.
\end{proof}

One may use an algebraic closure of any coefficient field here. For
instance, well order its polynomials and adjoin splitting fields successively,
adjoining a root by taking the quotient by an irreducible factor.
Take unions at limit stages and repeat this procedure countably many
times. Each polynomial over the union has its coefficients in one stage
and splits in the next.

\subsection{A triangle inequality}
\begin{lem}\label{lem:triangle}
For any three distinct labels $i,j,h$ and any prime divisor $D$,
\[
 d_{ij}(D)\le d_{ih}(D)+d_{jh}(D).
\]
\end{lem}

\begin{proof}
If the other $r-2$ coordinates are dependent in $K(D)$, all three numbers vanish. Otherwise let $J_0$ be the field generated by these $r-2$ images over $K$. Then $M_0=K(D)$ has transcendence degree one over $J_0$. Choose one of the three coordinate images transcendental over $J_0$ and denote it by $t$. The extension $M_0/J_0(t)$ is finite and separable.

The order of a nonzero fractional power series is its least exponent,
and its pole order is the maximum of zero and the negative of its order.
Give the zero series order $+\infty$ and pole order zero.
At every monic irreducible $p\in J_0[t]$, expand $t$ at a root of $p$ with parameter $p(t)$. This can be done recursively, since at each positive order the unknown coefficient is multiplied by the nonzero derivative at the root. The order of a nonzero rational function is its exponent of $p$, by first removing that power. At infinity use parameter $1/t$. At each place take all embeddings $\sigma$ over this expansion into the field of fractional power series over an algebraic closure of the residue field. The one-variable construction in Lemma~\ref{lem:series} gives all these embeddings. Adjoining generators successively gives as many embeddings as the degree, since at each stage the minimal polynomial splits into distinct linear factors.

For $a\in M_0$ sum the pole orders of $\sigma a$, counting a regular element as zero, over all these embeddings and places, with weights $\deg p$ at finite places and $1$ at infinity. An element algebraic over $J_0$ contributes zero, since it satisfies an equation with constant coefficients. For transcendental $a$ the sum is $[M_0:J_0(a)]$. Indeed, write its primitive irreducible relation as $G(t,Z)$ with leading coefficient $G_m(t)$ in $Z$. At each place
\[
 \prod_\sigma (Z-\sigma a)
   =\left(G(t,Z)/G_m(t)\right)^{[M_0:J_0(t,a)]}.
\]
The minimum coefficient order is additive under multiplication, by dividing each polynomial by a coefficient of minimal order and multiplying the nonzero reductions. The negative of this minimum on the left is the local sum of pole orders. For $G$ the minimum is zero at every finite place and $-\deg_t G$ at infinity. The weighted sum of orders of $G_m$ vanishes by factorization. This proves finiteness and gives the claimed total, since $G$ remains irreducible in $J_0(Z)[t]$ and hence $\deg_t G=[J_0(t,a):J_0(a)]$.

In the equation for the three coordinates over $J_0$, the only terms of degree two in any individual coordinate are the three squares. If the pole order of $y_h$ exceeded the sum of the other two pole orders, its square would be the unique term of largest pole order. Thus it cannot do so in any expansion. Summing proves the assertion, since the total for $y_h$ equals $2d_{ij}(D)$.
\end{proof}

\subsection{Pole orders on a conic}
For coordinates $u=y_i,v=y_j$, invert all nonzero polynomials in the remaining coordinates $z$ and write $J_1=K(z)$. Over $J_1$ the element $U^2-4$ is a nonsquare, since $U-2$ and $U+2$ are distinct linear polynomials in any one of the $z_a$ over the field of the others. Adjoin a root $\lambda$ of $\lambda^2-U\lambda+1=0$ and put
\[
 h=\frac{V}{U-2},\qquad N=\frac{T+V^2/(U-2)}{U^2-4}.
\]
Then $N\ne0$ by the discriminant computation. On translating \eqref{eq:genericpair}, we have
\[
 ((u-h)-\lambda(v-h))((u-h)-\lambda^{-1}(v-h))=-T-V^2/(U-2).
\]
Thus over $J_1(\lambda)$ the ring is the Laurent polynomial ring in $t$, with
\begin{equation}\label{eq:pairparam}
 t=\frac{\lambda(u-h)-(v-h)}{\lambda-\lambda^{-1}},
 \qquad u=h+t+N/t,\qquad v=h+\lambda^{-1}t+\lambda N/t.
\end{equation}
Indeed the conjugate of $t$ under $\lambda\mapsto\lambda^{-1}$ is $N/t$, and the displayed substitutions are inverse. In particular the orders at zero and infinity of any $g\in E^\times$ are equal.

\begin{lem}\label{lem:conicdegree}
For $g\in E^\times$, $d_{ij}(\operatorname{div}g)$ is minus the order at either end of \eqref{eq:pairparam}. For an ideal $I\ne0$ the common zeros of its generators on the conic over an algebraic closure of $J_1$, away from the two ends and counted with their minimum multiplicities, number $2d_{ij}(D_I)$.
\end{lem}

\begin{proof}
A prime divisor survives localization precisely when $d_{ij}(D)>0$. Its residue field there is $K(D)$, since its residual coordinate algebra is generated over $J_1$ by finitely many algebraic elements and hence is a field. Conversely, any point with nonzero finite parameter over the algebraic closure gives such a prime by evaluation. The residue field degree is $2d_{ij}(D)$. After extension to the algebraic closure it gives this many distinct points, and a local parameter at $D$ has order one at each. In detail, the quotient by the parameter in the local ring is the residue field. Extending the base field commutes with taking this quotient and with localization, by extending coefficients in the defining relations and fractions. The extended quotient splits as a product of copies of the algebraic closure, by adjoining generators of the residue field one at a time and factoring their separable minimal polynomials. Localization at each point thus gives a field modulo the parameter, so the parameter generates the maximal ideal at that point. This proves the assertion for ideals. For a nonzero polynomial function on the chart, its Laurent exponents at the two extremes are opposite. After removing its lowest power of $t$, the resulting polynomial has nonzero constant term and degree twice the pole order at infinity. Factoring it proves the first assertion for such functions and division gives the general statement.
\end{proof}

\subsection{Exponents in the descending charts}
In the initial chart use the large root expansion
\begin{equation}\label{eq:largeroot}
 x_0=\frac{U_0}{2}\left(1+\sqrt{1-4Q/U_0^2}\right).
\end{equation}
In the power series ring $K[[x_1^{-1},\ldots,x_r^{-1}]]$, the element $U_0/(A\prod_i x_i)$ has constant term one and $Q/U_0^2$ has constant term zero since $r\ge2$. We choose the square root with constant term one. Successively equating coefficients determines the square root by division by two. The expression for $x_0$ is $A\prod_i x_i$ times a unit with constant term one. Substitution gives an embedding of $\mathcal A$ into this series ring with the $x_i$ adjoined, by irreducibility of the quadratic.

For $g\in\mathcal A\setminus\{0\}$ the exponents in the resulting series are bounded above in each coordinate. Only finitely many therefore have scalar product with $\ell=(\ell_1,\ldots,\ell_r)^t$ above any fixed bound. Denote the exponent of largest scalar product by $v_g$, unique by independence. Then
\[
 w(g)=v_g\cdot\ell .
\]
To justify the comparison in $\mathcal H$, put $b=x_0/(A\prod_i x_i)$ and divide the quadratic by $(A\prod_i x_i)^2$. Its linear coefficient is $-U_0/(A\prod_i x_i)$ and its constant coefficient has negative weight. The other root has negative weight, since $w(b)=0$ and the product has negative weight. The truncation $b_m$ of the series for $b$ to total inverse degrees below $m\ge1$ has weight zero. Its residual polynomial value in this quadratic has weight at most $-m\min_i\ell_i$, by cancellation of all lower inverse degrees. Factoring this value as the product of the two root differences gives $w(b_m-b)\le-m\min_i\ell_i$. Substitution into any fixed polynomial $g$ increases this error bound by at most a fixed additive constant, proving the comparison. For fractions extend $v_g$ by subtraction, since the leading terms multiply. More generally let $\rho$ be a real-valued valuation of $E$ trivial on $K$, put
$p_i=-\rho(x_i)>0$ for $i>0$, and suppose
$-\rho(x_0)=\sum_{i>0}p_i$. If the scalar product with $p=(p_i)_{i>0}$
has a unique maximum on the support of a polynomial function $g\ne0$,
the same truncations, with $w$ replaced by $-\rho$, give
$-\rho(g)=\max_\nu p\cdot\nu$. In particular this equals $p\cdot v_g$
when $v_g$ remains the unique maximizing exponent. For fractions subtract
the signed values when both maxima are unique.

Number the $r$ nonmaximum positions as follows. When position $j$ becomes the new maximum, assign its former number to the new root replacing the old maximum. Physical labels stay with their coordinates. Let $B_j$ be the identity matrix with row $j$ replaced by ones. If the successive positions promoted to the maximum are $j_1,\ldots,j_a$, set
\[
 M=B_{j_1}\cdots B_{j_a},\qquad \ell=M\ell^\circ ,
\]
where $\ell^\circ$ is the current vector of nonmaximum weights. The identity follows by reversing the weight subtraction at each step. Each $B_j$ has determinant one.

The columns of $M$, normalized to have sum one, all converge to $\ell/\sum_i\ell_i$. Indeed let $m_i$ be the column sums and put $b_*=(\sum_i m_i)/(r-1)$. Initially $m_i\le b_*$ and $m_i+m_j\ge b_*$ for $i\ne j$. Right multiplication by $B_j$ keeps column $j$, adds it to every other column and increases $b_*$ by $m_j$, preserving these inequalities. At a change of selected position, the newly selected column already has sum at least that of the previously selected one and hence at least $b_*/2$. In fact, if the preceding selected position was $h$, then $m_j\ge m_h$
and $m_j+m_h\ge b_*$. Each updated normalized column contains the selected normalized column with coefficient at least $1/3$, since $m_j/(m_i+m_j)\ge1/3$. The selected column itself stays fixed. Removing $1/3$ of this
common column from each normalized column leaves $2/3$ times a point
of the old convex hull. The diameter of the convex hull thus decreases by a factor at most $2/3$ at every change and never increases. Changes occur infinitely often by Lemma~\ref{lem:stable}, and $\ell/\sum_i\ell_i$ belongs to every convex hull. This proves convergence.

\begin{prop}\label{prop:div}
Every prime divisor $D$ determines a vector $v_D\in\tfrac12\Z^r$ such that
\[
 c(D)=v_D\cdot\ell>0 .
\]
For every sufficiently deep descending chart, let $c_0$ be its maximum label, $h_1$ the label just replaced and $M=M_-B_{h_1}$. In subscripts of $B$ and of the coordinate vectors $e_i$ use the current nonmaximum position of a label. Then
\begin{equation}\label{eq:deep}
 \begin{aligned}
 d_{c_0i}(D)&=v_D\cdot M e_i &&(i\ne c_0),\\
 d_{h_1i}(D)&=v_D\cdot M_- e_i &&(i\ne c_0,h_1),\\
 d_{ij}(D)&=v_D\cdot M_-(e_i+e_j) &&(i,j\ne c_0,h_1,\ i\ne j).
 \end{aligned}
\end{equation}
With additive extension to divisors,
$v_{\operatorname{div}g}=v_g$ and $c(\operatorname{div}g)=w(g)$ for $g\in E^\times$. In particular
\[
 0\ne g\in\mathfrak p_D\quad\Longrightarrow\quad w(g)\ge c(D).
\]
\end{prop}

\begin{proof}
First take $\operatorname{div}g$ for $0\ne g\in\mathcal A$ and $v_g$ in \eqref{eq:deep}. By Lemma~\ref{lem:conicdegree}, start at the chosen pair in the current chart with pole orders one for these two labels and zero for the others. Reverse the descent to the initial chart. Each new pole order is the sum of those retained. As long as only the two original labels are exchanged, both orders remain one by \eqref{eq:pairparam}, since exchanging $u$ sends $t$ to $\lambda^2 N/t$ and exchanging $v$ sends $t$ to $N/t$. The first exchange outside this pair gives order two. Each subsequent exchange retains the preceding maximum and at least one more positive order, because the word has no adjacent equal labels and at least three orders are now positive. The sum is then strictly larger than every previous order. In these exchanges the coefficient at the predicted order is the product of the leading coefficients of the retained positive-order coordinates times
\[
 A\prod_{i\in I_0} y_i-B\sum_{i\in I_0}\prod_{j\in I_0\setminus\{i\}}y_j ,
\]
where $I_0$ indexes the retained zero-order coordinates at that step. This quantity is nonzero because the zero-order coordinates are untouched independent base variables, and $A\ne0$.

For the pair $c_0,i$ the nonmaximum order vector is initially $e_i$, and the maximum order is its component sum. Reversing a descent at position $j$ preserves this sum rule and multiplies the vector by $B_j$. We arrive at $Me_i$. For the pair $h_1,i$, the first reversed step exchanges $h_1$ and leaves the preceding chart with nonmaximum vector $e_i$ and maximum order one. For the pair $i,j$ in the last line it leaves vector $e_i+e_j$ and maximum order two. This gives the vectors in the last two lines after multiplication by $M_-$.

All three types of vectors, after normalization, tend to $\ell/\sum_i\ell_i$, so eventually every component is positive. The maximizing exponent $v_g$ remains unique in a neighborhood of this normalized direction. Indeed, restricting all components of the direction to a fixed positive lower bound leaves only finitely many competitors, by the coordinatewise upper bound on the support. Since the pole order of $x_0$ is the sum of the other pole orders, the comparison following \eqref{eq:largeroot} gives precisely the asserted formulas for $\operatorname{div}g$.

In particular $d_{ij}=d_{ih_1}+d_{jh_1}$ on this principal divisor whenever $i,j$ are distinct and different from $h_1$. For $i=c_0$ use $B_{h_1}e_j=e_j+e_{h_1}$ and $B_{h_1}e_{h_1}=e_{h_1}$. Given $D$, choose any $0\ne g\in\mathfrak p_D$. Its divisor is effective and contains $D$, so Lemma~\ref{lem:triangle} forces the equality on $D$ separately in every sufficiently deep chart.

Set $a_i=d_{c_0i}(D)$ in such a chart. When position $j$ becomes the next maximum, all projection degrees involving label $c_0$ are unchanged, since the projections omit the exchanged coordinate. The new center of the triangle equalities is $c_0$. Thus $a'_j=a_j$ and $a'_i=a_i+a_j$ for $i\ne j$, giving $a'=B_j^t a$. Consequently $v_D=(M^t)^{-1}a$ is fixed from this depth onward and has half-integral components. This proves the first line of \eqref{eq:deep}. Subtracting $d_{c_0h_1}$ from $d_{c_0i}$ gives the second line and adding the resulting degrees gives the third. The residual nonmaximum coordinates contain $r-1$ independent elements because the maximum satisfies a monic equation over them. Hence some $a_i>0$ and $v_D\cdot\ell=a\cdot\ell^\circ>0$. The first line for a principal divisor and its finitely many components, at a common depth, gives $v_{\operatorname{div}g}=v_g$ by invertibility of $M$. Taking quotients extends the identity to $E^\times$. The lower bound follows by additivity and positivity.
\end{proof}

\section{Finite extensions of the active field}\label{sec:closure}

Keep the hypotheses and notation of Section~\ref{sec:divisors}.
We first identify the elements of small denominator in a finite
extension. We then use a pair of coordinates to determine the extension.

\subsection{A dimension bound}
Let $E\subseteq L\subseteq\mathcal H$ with $d=[L:E]<\infty$.
Use \eqref{eq:largeroot} to embed $E$ in the series field over an
algebraic closure of $K$. Its $d$ extensions to $L$ exist by
Lemma~\ref{lem:series} and separability. For each $a\in L^\times$ at
least one of these embeddings has leading weight $w(a)$. Indeed the
polynomial $\prod_\sigma(Z-\sigma a)$ is the minimal polynomial over
$E$ raised to $[L:E(a)]$, since every embedding of $E(a)$ has that
many extensions. Give $Z$ weight $w(a)$. If every factor had a unique
heavier term, their product would have a unique dominant term.
The comparison for $E$ following \eqref{eq:largeroot} would then give a
unique term of greatest weight upon evaluation at $a$ in $\mathcal H$,
which is impossible.

Write $X$ and $Y$ for the nonmaximum tuples before and after a
descending step at position $j$. The old $X_j$ becomes the new large root,
equal to $A\prod_i Y_i$ times a unit in the inverse variables with
constant term one. The remaining $X_i$ stay unchanged.
A monomial of exponent $\nu$ acquires leading exponent $B_j^t\nu$,
with all other exponents differing from this by nonpositive integer
vectors. Choose a common denominator $b_0$ for the images, under all
$d$ embeddings, of a finite set of generators of $L/E$. The inverse
construction shows that field operations preserve the exponent lattice
$b_0^{-1}\Z^r$. Choose
a $b_0$th root of $A$ and take the $b_0$th root of the unit with constant
term one by successively solving for coefficients by division by $b_0$.
The leading weight is preserved and all extra terms have smaller weight.
Thus substitutions are defined above every weight bound by finitely
many operations. They preserve the allowed supports by transforming
their generators and adding the negative coordinate vectors.
They also preserve the choice of the large root for the old equation,
since the weight of that root distinguishes it from the other root.
Distinct images remain distinct, giving all the extensions of the new
chart embedding.

After a sequence of steps the leading exponent becomes $M^t\nu$.
All additional differences are still coordinatewise nonpositive since
the matrices $B_j$ are nonnegative. For each negative-weight generator
$g$ the convergence of normalized columns in Section~\ref{sec:divisors}
implies $M^tg<0$ in every coordinate at all sufficiently large depths.
Consequently, for any fixed finite set in $L$, all its images then
have supports with common upper bounds
\begin{equation}\label{eq:rect}
 \nu_i\le C_i^\circ,\qquad C^\circ=M^t v_0,\qquad
 \ell^\circ\cdot C^\circ=\ell\cdot v_0 ,
\end{equation}
where $v_0$ is a coordinatewise nonnegative upper bound for the finitely
many original initial points. Define $\theta_{ij}$ using the coordinates
and partial derivatives of the current chart. Each $\theta_{ij}$ increases
each support bound by at most $r$. In fact on series it acts as
$\sum_a (\theta_{ij}Y_a)\partial_{Y_a}$.
The multipliers are zero or signed partial derivatives of $f$, of degree
at most $r$, and each chart coordinate has support bounded by one in each
component. Termwise partial differentiation decreases one exponent by one.
The formula agrees with the field derivation on all images by uniqueness
of extension from $K(Y)$ to separable algebraic elements.

Let $W\subseteq L\cap R$ be a finite dimensional $K$-space. Suppose
that, in a given chart, all images of a generating set have exponents
bounded above coordinatewise by $N_i\ge0$. We claim that
\begin{equation}\label{eq:capacity}
 \dim_K W\le d\prod_{i=1}^r
 \left(1+\frac{\ell^\circ\cdot N}{\ell_i^\circ}\right).
\end{equation}
The value group of $E$ is $\sum_i\Z\ell_i^\circ$, since in this chart
its series have integral exponents and the $Y_i$ realize the generators.
Its residue field for $w$, the quotient of $\{w\le0\}$ by $\{w<0\}$,
is $K$. Indeed a series of leading weight zero has leading exponent
zero and leading coefficient in $K$, and subtracting it lowers the
actual weight. Denote the value group index for $L/E$ by $e$ and
the residue degree by $f_{\rm res}$. Then $ef_{\rm res}\le d$. To see this, choose elements
of $L^\times$ representing distinct weight cosets and multiply each by
the same list of weight-zero elements with independent residues over
$K$. The products are independent over $E$. In a relation the terms
of greatest weight belong to just one coset. Divide by its representative
and by a coefficient of greatest weight in that coset. Reduction gives
a nontrivial relation on the residues. This argument applies to all
finite choices, proving finiteness as well as the inequality.

Each nonzero element of $W$ has nonnegative weight, attained in some
image by an exponent $\nu\in\Q^r$. These exponents lie in at most $e$
translates of $\Z^r$, by rational independence. In each translate,
\[
 0\le N_i-\nu_i\le(\ell^\circ\cdot N)/\ell_i^\circ .
\]
Hence only finitely many weights occur. For each weight the quotient
of the subspace of weights at most this value by that of smaller weights
has dimension at most $f_{\rm res}$. Divide by an element of this weight and
reduce in the residue field to obtain an injection. Summing gives
\eqref{eq:capacity}.

\subsection{Poles at prime divisors}
\begin{prop}\label{prop:integral}
For every finite extension $E\subseteq L\subseteq\mathcal H$, the integral
closure of $\mathcal A$ in $L$ is $L\cap R$. Every $K$-derivation $\theta:\mathcal A\to\mathcal A$ extends to a derivation of $L$ preserving this ring.
In particular $E\cap R=\mathcal A$.
\end{prop}

\begin{proof}
First, a derivation $\theta$ of $\mathcal A$ over $K$ extends by the
quotient rule and separability. A short basis on $L$ restricts to a
short basis on $E$ by Proposition~\ref{prop:short}, since each small
basis of $E$ is a small basis of $L$ and both fields have transcendence degree $r$. Express $\theta$
over $\mathcal H$ in that basis, using its values on the coordinates.
Each coefficient multiplied by any maximal minor of the coordinate
derivative matrix belongs to $R$ by the column formula of Section~\ref{sec:arithmetic}. By Lemma~\ref{lem:minors}
the coefficients belong to $R$. Hence $\theta(L\cap R)\subseteq L\cap R$.
An element of $L$ integral over $\mathcal A$ belongs to $R$ by the
integral closedness proved in Section~\ref{sec:scale}.

Suppose $a\in L\cap R$ is not integral. Replace $L$ by $E(a)$ and put $d=[E(a):E]$.
Some coefficient of the monic minimal polynomial is outside $\mathcal A$.
Write it as $a_0+a_1\xi$ by \eqref{eq:quadbase}, and choose an irreducible
factor $p\in K[X]$ of a reduced denominator of $a_0$ or $a_1$.
Choose $X_j$ occurring in $p$, so that $\partial_jp$ is nonzero
modulo $p$. With the other variables $u$ fixed at their residue classes
in $k_p=\Frac(K[X]/(p))$, solve $p=T_0$ for $X_j$ as a series with its
given residue and coefficients in $k_p$. Each successive equation has
coefficient $\partial_jp\bmod p$. This embeds $K(X)$ into $k_p((T_0))$,
since removal of the highest power of $p$ from a polynomial leaves one
with nonzero residue.

Pass to fractional power series in $T_0$ over $\overline{k_p}$,
as in Lemma~\ref{lem:series}. If $p\nmid\Delta_0$, both choices of $\xi$ have order zero. At least one makes $a_0+a_1\xi$ have a pole, by
taking the sum and difference of the two choices. If $p\mid\Delta_0$,
the order of $\xi$ is $1/2$ by squarefreeness, so integer and half-integer
orders cannot cancel. Split the minimal polynomial by Lemma~\ref{lem:series}.
A root has a pole, for otherwise all the coefficients would be regular.
Choose that image of $a$ and write $\rho$ for the resulting order on $L$.
It is nonnegative on $\mathcal A$, and its positive-order ideal there
is a prime divisor $D$ since it contracts to $(p)$ in $K[X]$.
For a parameter $\pi$ at $D$, the quadratic projection gives
\[
 p=\pi^b W_0,\qquad b\in\{1,2\},\qquad
 W_0\in\mathcal A_{\mathfrak p_D}^\times,\qquad \rho(\pi)=1/b .
\]

In any descending chart choose $r-1$ coordinates independent in $K(D)$.
For the two remaining coordinates $i,j$ take their separate minimal
equations over the independent ones and clear denominators.
Their partial derivative matrix in $i,j$ is diagonal and invertible at
$D$. In the ambient polynomial ring localized at the inverse image of
$\mathfrak p_D$, both equations belong to $(f,\widetilde\pi)$, where
$\widetilde\pi$ is a lift of $\pi$. Indeed modulo $f$ the localized
maximal ideal is generated by $\pi$. Differentiating and reducing shows
that $f,\widetilde\pi$ also have independent rows in these two columns.
The determinant in these columns is
$f_i\partial_j\widetilde\pi-f_j\partial_i\widetilde\pi$ modulo the prime.
Thus $\theta=\theta_{ij}$ satisfies $\rho(\theta\pi)=0$.
It preserves the local ring by the quotient rule, so differentiating
$p=\pi^b W_0$ gives $\rho(\theta p)=1-1/b$.

In the expansion with parameter $T_0$ we have
\[
 \theta=(\theta p)\partial_{T_0}+\sum_h(\theta u_h)\partial_{u_h}.
\]
The coefficient derivations extend from $K(u)$ to the algebraic closure
of $k_p$ by separability, since $k_p/K(u)$ is finite. The displayed
formula agrees on $p,u$ and hence throughout the finite extension of
$K(p,u)$ in question. All $\theta u_h$ have nonnegative order.
On a series of negative order the first summand lowers the order by
exactly $1/b$ and the others cannot lower it. In this chart it follows
that $\rho(\theta^m a)=\rho(a)-m/b$ for every $m\ge1$.

Put $s=\sum_i\ell_i^\circ$ and $c_*=c(D)>0$. In this chart take the family in $L\cap R$ given by
\[
 (\theta^m a)Y^\alpha,\qquad
 1\le m\le\lfloor1/s\rfloor,\qquad
 0\le\alpha_i\le\left\lfloor\frac{c_*}{2r\ell_i^\circ}\right\rfloor,
 \qquad \alpha_i\in\Z .
\]
For a fixed $m$ every nontrivial linear combination of the displayed
monomials $Y^\alpha$ over $K$ is nonzero and has weight at most $c_*/2$.
By Proposition~\ref{prop:div} it lies outside $\mathfrak p_D$, so it has
order zero. Different $m$ therefore give distinct orders and the entire
family is independent. Its cardinality is at least
\[
 \lfloor1/s\rfloor\left(\frac{c_*}{2r}\right)^r
 \bigg/\prod_i\ell_i^\circ .
\]
By \eqref{eq:rect} for $a$ and the derivative bound we may take
$N_i=C_i^\circ+r/s+c_*/(2r\ell_i^\circ)$ in \eqref{eq:capacity} for
all sufficiently deep charts. Since $\ell^\circ\cdot N=\ell\cdot v_0+r+c_*/2$, the dimension is at most a fixed constant
times $1/\prod_i\ell_i^\circ$ once $s<1$. This contradicts $s\to0$.
Finally $\mathcal A$ is integrally closed by \eqref{eq:quadbase} and
its proof, which gives the assertion for $L=E$.
\end{proof}

\subsection{Extensions in one variable}
\begin{lem}\label{lem:onevar}
Let $J_0$ be a field of characteristic zero and $M_0/J_0(t)$ a finite
extension.
\begin{enumerate}
\item If $\partial_t$ preserves the integral closure of $J_0[t]$ in $M_0$,
then each element of that closure is killed by a power of $\partial_t$.
\item If $J_0$ is relatively algebraically closed in $M_0$ and
$t\partial_t$ preserves the integral closure of $J_0[t,t^{-1}]$, then
\[
 M_0=J_0(t)(s),\qquad s^e=a t,\qquad a\in J_0^\times,\qquad
 e=[M_0:J_0(t)] .
\]
\end{enumerate}
\end{lem}

\begin{proof}
Write $D$ for the derivation in either assertion. Choose a $J_0(t)$-basis
$b_i$ of $M_0$ of elements integral over the given ring by clearing
denominators in monic equations. For an integral element $b$ the traces
$\Tr(b_iD^m b)$ belong to the given ring for all $m\ge0$. Here the trace
is the sum over embeddings, hence integral over the ring, and lies in the
base field since it is a multiple of the sum of the distinct conjugates.
Both rings are integrally closed by factorization. These traces determine
$D^m b$. Indeed, if all traces against a nonzero element were zero,
linearity would give zero trace against its inverse, whereas the trace
of one is the extension degree.

Expand all conjugates at infinity by Lemma~\ref{lem:series}.
Differentiation agrees with termwise differentiation by separability.
For $\partial_t$ the largest exponent of $t$ decreases by at least
one at each step when the derivative is nonzero. Thus for large $m$
each trace polynomial has only negative powers in its expansion, so
is zero. This proves the first assertion.

For $t\partial_t$ use also the expansions at zero. Both pole orders
are bounded throughout the iteration, including multiplication by each
fixed $b_i$. Thus all traces have exponents in a fixed finite interval.
The $D^m b$ span a finite dimensional $J_0$-space by the injectivity just
proved. Hence $P(D)b=0$ for some nonzero $P\in J_0[Z]$. In a fixed
embedding at zero each occurring exponent $\alpha$ satisfies
$P(\alpha)=0$. There are finitely many, and interpolation by
$\prod_{\beta\ne\alpha}(D-\beta)/(\alpha-\beta)$ over the other
occurring exponents shows that the separate monomials belong to $M_0$.

Apply this to all $b_i$. The group generated by their exponents and $1$
is $\frac1h\Z$ for a positive integer $h$, by clearing denominators.
Multiplying and dividing the monomials and $t$ gives a monomial $s$
of exponent $1/h$. Any quotient of monomials of equal exponent lies
in $J_0$. Indeed it is killed by $D$, so differentiating its monic
minimal equation shows that all coefficients are killed by $D$, since
the differentiated polynomial has smaller degree. The rational functions
killed by $D$ belong to $J_0$, by differentiation of a reduced fraction
in characteristic zero. Relative algebraic closedness now applies.
It follows that $s^h/t\in J_0^\times$ and all $b_i$ belong to $J_0(t)(s)$.
The first $h$ powers starting at one are independent over $J_0(t)$ by
their distinct exponents modulo $\Z$. Hence $h=e$.
\end{proof}

\subsection{The base of a conic}
\begin{prop}\label{prop:closed}
The field $E$ is relatively algebraically closed in $\mathcal H$.
\end{prop}

\begin{proof}
We first record a consequence of the large coefficient. As
$B=kP_S\ge k$, $A\le 2nB$ and $C\le nP_S^2$, we have
\begin{equation}\label{eq:nodouble}
 4A^2 C \le \frac{16n^3}{k^2} B^4 < \frac18 B^4
 \le (B^2-4)(B-2)^2 .
\end{equation}
Indeed $k^2>128n^3$ and $B\ge4$ eventually, and the last ratio to
$B^4$ is at least $(3/4)(1/2)^2$.

Take any finite $E\subseteq L\subseteq\mathcal H$ and use the notation
$u,v,z,U,V,T$ of \eqref{eq:genericpair}. Put $J_0=K(z)$ and
$H_0=(U-2)T+V^2$. The homogeneous matrix of this conic has determinant
$-(U+2)H_0/4\ne0$, by the discriminant computation in
Section~\ref{sec:divisors}. A product of two linear forms would give a
matrix of rank at most two. Thus the equation remains irreducible over
every algebraic extension of $J_0$. In particular for a finite extension
$J_2/J_0$ we have $[EJ_2:E]=[J_2:J_0]$. Indeed $v$ is transcendental
even over $J_2$, and $u$ has degree two over both $J_0(v)$ and $J_2(v)$,
by the monic equation and factorization after clearing denominators.
The relative algebraic closure $J_1$ of $J_0$ in $L$ therefore has degree
at most $[L:E]$, by applying the equality to each finite subextension.

We first check that modulo each irreducible $p\in K[z]$ the conic over
the fraction field of $K[z]/(p)$ has a component of multiplicity one.
A double line would be a square $(u\mp v+a)^2$ by the two square
coefficients. Comparing the others gives either
\[
 U=2,\quad V=T=0,\qquad\text{or}\qquad U=-2,\quad V^2=4T .
\]
If $z$ is a single variable, $U=Az-B$, $V=Bz$, $T=z^2+C$.
At $U=2$ we have $V\ne0$, while at $U=-2$ the second
possibility is precisely the equality excluded by \eqref{eq:nodouble}.

Suppose now that $z$ has at least two entries.
No $z_i$ divides $U-2$, excluding the first possibility. As a polynomial
in $z_1$, $U+2$ has constant coefficient $2-BP_1$ and leading coefficient
$P_1(A-B\sum_{i>1}1/z_i)$, where $P_1=\prod_{i>1}z_i$.
The constant coefficient is primitive and linear in $z_2$, hence
irreducible. For two entries it is coprime to $Az_2-B$, since
$B\ge k>4n$ and $A\le2nB$ imply $B^2>2A$.
For at least three entries, fixing $P_1=2/B$ leaves the sum of
reciprocals nonconstant, as one sees by varying two nonzero entries
with their product fixed. Hence the constant coefficient does not
divide the leading one. In both cases $U+2$ is primitive and linear
in $z_1$, hence irreducible. At $z_1=0$, $P_1=2/B$, taking the other
entries nonzero in $K$, we have $U=-2$ and $V^2-4T<0$.
Thus $U+2$ does not divide $V^2-4T$.

For a fixed $p$ localize $K[z]$ at $(p)$ and then the conic ring at
a multiplicity-one component above $p$. Its local ring $O$ is a
discrete valuation ring with parameter $p$. Indeed, the reduction
of the equation is a product of the selected irreducible factor with
a factor invertible at its generic point. Lifting this factorization
shows that the selected factor belongs to $(p)$ there. The principal
maximal ideal argument in Section~\ref{sec:divisors} applies.
In particular $O\cap J_0=K[z]_{(p)}$. One of $f_u,f_v$ is a unit there,
since some partial derivative of the selected factor is nonzero modulo
that factor. If $f_u$ is a unit, lift the base partial
$\partial_{z_i}$ to the derivation
\[
 \partial_{z_i}-(f_{z_i}/f_u)\partial_u
\]
fixing $v$, and interchange $u,v$ if necessary. This derivation preserves
$O$ and its integral closure in $L$ by Proposition~\ref{prop:integral},
as it is a polynomial tangent derivation divided by a unit. Here
integral closure commutes with localization. In a monic equation over a
localization, multiplication of the root by a common denominator of the
coefficients makes it integral over the original ring. The quotient
rule then preserves the localized closure.

Let $b\in J_1$ be integral over $K[z]$. The lifted derivation on $b$
is the unique extension of $\partial_{z_i}$ to $J_1$, so belongs to
$J_1$ and is integral over $O$. Write $b_i=\partial_{z_i} b$.
The minimal polynomial of $b_i$ over $J_0$ stays
irreducible over $E$ by the degree equality above. Its coefficients are
integral over $O$ as symmetric polynomials in integral conjugates, hence
belong to $O\cap J_0$. This holds for every $p$, so they are polynomials
in $z$, by factoring their denominators. The choice of the component or of the lift has no effect on the
derivative of $b$, by uniqueness on $J_1/J_0$. Thus all the base partials
preserve the integral closure of $K[z]$ in $J_1$.

Localizing the other variables to their rational function field,
Lemma~\ref{lem:onevar}(1) gives a power of each partial killing $b$.
The partials commute since their commutators vanish on $J_0$ and the
extension is separable. If $\partial_{z_i}^m b$ is the last nonzero
derivative in one variable, subtract $(\partial_{z_i}^m b)z_i^m/m!$
and repeat in lower degrees. The coefficients so obtained are killed
by $\partial_{z_i}$, and applying the same procedure to the other
variables gives a polynomial with coefficients killed by all partials.
Each such coefficient is algebraic over $K$ by differentiating its
monic minimal equation over $J_0$ and using the reduced fraction argument
in each variable. Since $K$ is relatively algebraically closed in
$\mathcal H$, the coefficients belong to $K$. Any element of $J_1$ can
first be multiplied by a nonzero base polynomial to make it integral.
Consequently $J_1=J_0$.

\smallskip
\noindent\textit{The two components of a singular conic.}
Let $\lambda$ be a root of $\lambda^2-U\lambda+1=0$ and put $J'=J_0(\lambda)$.
The discriminant $U^2-4$ is nonsquare as a polynomial with two simple
roots in $z_1$ over the rational functions in the other variables.
Since $J_1=J_0$, adjoining $\lambda$ to $L$ also has degree two.
Moreover $J'$ is relatively algebraically closed in $LJ'$.
For an element $a+b\lambda$ algebraic over $J'$ with $a,b\in L$,
subtracting its conjugate under $\lambda\mapsto\lambda^{-1}$ shows
that $b$, then $a$, are algebraic over $J_0$ and hence in $J_0$.

We record the effect of this quadratic extension on integrality.
Put $\delta=U^2-4$ and $\mathcal B=\mathcal A[1/\delta]$.
Write $S$ for the integral closure of $\mathcal B$ in $L$.
The integral closure of $\mathcal B[\lambda]$ in $LJ'$ is $S[\lambda]$.
Indeed if $a+b\lambda$ is integral, its conjugate is also integral over
$\mathcal B$, by transitivity. Their difference divided by
$\lambda-\lambda^{-1}$ is integral since
$(\lambda-\lambda^{-1})^{-1}=(\lambda-\lambda^{-1})/\delta$.
Thus $b,a\in S$. The reverse inclusion follows from integrality.
Every polynomial tangent derivation preserves $S[\lambda]$, since it
preserves $S$ and
$(2\lambda-U)D\lambda=\lambda\,DU$ with $2\lambda-U$ a unit.
These statements persist under localization.

Put
\[
 h=\frac{V}{U-2},\qquad
 q=(u-h)-\lambda(v-h),\qquad q'=(u-h)-\lambda^{-1}(v-h).
\]
Completing the square in \eqref{eq:genericpair} gives
$qq'=-H_0/(U-2)$. The change of coordinates is invertible over $J'$.
After inverting the nonzero base polynomials and adjoining $\lambda$,
the ring becomes $J'[q,q^{-1}]$ with fraction field $EJ'$.
The derivation $f_u\partial_v-f_v\partial_u$ fixes $J'$ and sends $q$
to $(\lambda^{-1}-\lambda)q$ by direct substitution. Thus
$q\partial_q$ preserves the integral closure in $LJ'$. By
Lemma~\ref{lem:onevar}(2),
\begin{equation}\label{eq:cyclicconic}
 LJ'=EJ'(s),\qquad s^e=a q,\quad a\in (J')^\times,\qquad
 e=[LJ':EJ']=[L:E].
\end{equation}

We find an irreducible $p\in K[z]$ of multiplicity one in $H_0$ which
does not divide $\delta$. If there are at least two variables, take
$z_1=0$, $P_1=-2/B$ with the remaining entries nonzero in $K$.
Here $U=2$, $T>0$, $V=0$ and
$\partial_{z_2}H_0=T\partial_{z_2}U=2T/z_2\ne0$.
The unique factor of $H_0$ through this point is simple and cannot
divide $U+2$. If it divided $U-2$, it would divide $V$, contrary
to the coprimality checked above.

In one variable the polynomial is
\[
 H_0=Az^3+(B^2-B-2)z^2+ACz-(B+2)C .
\]
When $C>0$, absence of a simple root over an algebraic closure would
give $H_0=A(z-t)^3$. Comparison gives $C=3t^2$, $At=3(B+2)$ and
$B^2-B-2=-9(B+2)$, hence $(B+4)^2=0$, impossible. A root at $U=2$
is excluded by $V\ne0$ and one at $U=-2$ by \eqref{eq:nodouble}.
When $C=0$, the root $(B+2-B^2)/A$ is nonzero and simple, since
$B=2$ is excluded. At this root $U=2-B^2\ne\pm2$.
In each case the irreducible factor containing the chosen root suffices.

Localize $K[z]_{(p)}[\lambda]$ at one prime over $p$.
The reduced quadratic is separable because $p\nmid\delta$, so the
resulting ring is a discrete valuation ring with parameter $p$, by
the simple factor argument above. Denote its order on $J'$ by $\rho_0$.
Denote this fixed local ring by $O_0$. Over $O_0$ the same change
of variables gives $qq'=pW$ with $W$ a unit. The local rings at the
two primes $(p,q)$ and $(p,q')$ are respectively
\[
 \big(O_0[q',q'^{-1}]\big)_{(p)},\qquad
 \big(O_0[q,q^{-1}]\big)_{(p)} .
\]
In the first ring we eliminated $q=pW/q'$ and in the second we
eliminated $q'=pW/q$. Thus both have parameter $p$ and induce the
same order $\rho_0$ on $J'$. The respective orders of $q$ are
one and zero. In each ring one of $f_u,f_v$ is a unit, as is seen by
differentiating $qq'$ in the two new coordinates. Choose $z_i$ with
$p\nmid\partial_{z_i}p$. Taking $w_0$ to be a coordinate among $u,v$
with unit partial, the polynomial tangent derivation
$D=f_{w_0}\partial_{z_i}-f_{z_i}\partial_{w_0}$ has $Dp$ a unit and
preserves the ring and its integral closure in $LJ'$.

In either local ring the order of $s^e$ must be divisible by $e$.
Otherwise multiply $s$ by a power of $p$ to arrange $s^e=p^m W_1$
with $0<m<e$ and $W_1$ a unit. This $s$ is integral, so $Ds$ is
integral. But
\[
 (Ds)^e=p^{m-e} W_1
 \left(\frac{m}{e}Dp+\frac{p\,DW_1}{eW_1}\right)^e
\]
belongs to the fraction field and has negative order, since the
residue characteristic is zero. This contradicts integral closedness
of the discrete valuation ring. Applied to \eqref{eq:cyclicconic},
the two divisibilities give $e\mid\rho_0(a)+1$ and $e\mid\rho_0(a)$.
Thus $e=1$ and $L=E$.
\end{proof}

\section{The derivatives of a nonconstant function}\label{sec:directions}

For $r\ge2$ we keep the notation of Section~\ref{sec:divisors}. We compare the $K$-space $\mathcal S(E)$ with the $E$-space of derivations $\Der_K(E,E)$. Both have dimension $r$ over their respective fields, and their bases give bases of $\Der_K(E,\mathcal H)$ over $\mathcal H$ by Proposition~\ref{prop:short} and evaluation on a transcendence basis.

\subsection{Weights of ideals}
For a nonzero ideal $I\subseteq\mathcal A$ let $\omega(I)$ be the weight of a generator of $IR$. Such a generator exists by finite generation and the gcd property of $R$, and any two generators differ by an element of $K^\times$.

\begin{lem}\label{lem:idealweight}
We have $\omega(I)=c(D_I)$. If $g\in E^\times$ and $w(g)\le\omega(I)$, then in every sufficiently deep descending chart and for every pair of distinct labels $i,j$,
\begin{equation}\label{eq:idealdegree}
 d_{ij}(\operatorname{div}g)\le d_{ij}(D_I).
\end{equation}
\end{lem}

\begin{proof}
Suppose $D_I=D_{I'}$. At the contraction of any maximal ideal $\mathfrak m$ of $R$ the localizations of $I$ and $I'$ coincide. Indeed, the contraction is zero or a prime divisor by Lemma~\ref{lem:minors}. At zero both ideals generate $E$, and at a prime divisor the order determines the ideal in the discrete valuation ring. Thus $IR_{\mathfrak m}=I'R_{\mathfrak m}$ for all $\mathfrak m$. If $u\in IR\setminus I'R$, the proper ideal $\{a\in R:au\in I'R\}$ is contained in a maximal ideal, contradicting local equality. Existence follows by well-ordering the elements of $R$ and successively adjoining each element whenever the ideal stays proper, taking unions at limit stages. This proves equality in $R$ by interchanging the ideals.

The divisor of the ideal $\mathfrak p_D$ is $D$, since its localization at $D$ has order one and distinct prime divisors are incomparable. Both $\omega$ and $I\mapsto D_I$ are additive under products of ideals, the latter by multiplying generators. We may therefore define $\omega(D_I)=\omega(I)$ on all effective divisors and extend by differences. On principal divisors $\omega(\operatorname{div}g)=w(g)$, first for elements of $\mathcal A$ and then for fractions.

Write $\delta=\omega-c$ on divisors. For each root exchange $\mu_i$, the induced substitution on the ring and on prime ideals gives
\[
 \delta(\mu_i^*D)=-\delta(D).
\]
Indeed, in the quadratic projection omitting coordinate $i$, let $q$ generate the contraction of $\mathfrak p_D$. The local parameters in Section~\ref{sec:divisors} show that $\operatorname{div}q=D+\mu_i^*D$ in the split case. In the other cases $\mu_i^*D=D$ and $\operatorname{div}q$ is $D$ or $2D$. Since $\delta$ vanishes on principal divisors, the formula follows.

Choose $0\ne G\in\mathfrak p_D$. Let $\phi^*$ substitute the coordinates of a descending chart in the original labels, without reordering. Substitution transports local parameters to local parameters. Thus $\operatorname{div}(\phi^*G)\ge\phi^*D$. By nonnegativity of $\omega,c$ on effective divisors and their agreement on principal divisors,
\[
 |\delta(D)|=|\delta(\phi^*D)|\le w(\phi^*G).
\]
This upper bound tends to zero, since $G$ has a fixed polynomial expression and all coordinate weights in the descending charts tend to zero. We conclude that $\omega=c$.

By Proposition~\ref{prop:div}, $(v_g-v_{D_I})\cdot\ell\le0$. In case of equality the vector difference is zero by half-integrality and rational independence. In case of strict inequality its scalar product with each column vector occurring in \eqref{eq:deep} is eventually negative, by the convergence of the normalized columns. Applying \eqref{eq:deep} to the finitely many prime divisors in question proves \eqref{eq:idealdegree}.
\end{proof}

\subsection{Derivations on the conics}
Suppose that a $K$-subspace $\mathcal V_0\subset\mathcal S(E)$ of dimension $0<s<r$ has the same $\mathcal H$-span as an $E$-subspace $\mathcal V\subset\Der_K(E,E)$. Then $\dim_E\mathcal V=s$. Put $p=r-s$. Take a basis $\eta_1,\ldots,\eta_p$ of the linear forms annihilating
$\mathcal V$. Their exterior product takes $p$ vectors $v_j$ to
$\det(\eta_i(v_j))$. Expand in the coordinate differentials and clear
denominators. This gives a nonzero alternating $p$-form $\alpha$, with polynomial coefficients in the exterior products of $dx_i$. Its kernel, consisting of the vectors that give zero in the first argument for all choices of the others, is $\mathcal V$. Indeed, a vector on which one of the forms is nonzero can be completed to a list on which their determinant is nonzero.

Let $I$ be generated by the values of $\alpha$ on all $p$-tuples of the initial $\theta_{ij}$. Extend a basis of $\mathcal V_0$ to a basis $D_1,\ldots,D_r$ of $\mathcal S(E)$. The only nonzero values on tuples of these basis vectors are, up to sign,
\[
 b_0=\alpha(D_{s+1},\ldots,D_r)\ne0 .
\]
In $R^{r+1}$ the columns of the $D_j$ and those of the $\theta_{ij}$ each generate all columns $v$ with $\sum_i f_i v_i=0$. For the first assertion, write $v$ in the basis of the $D_j$ over $\mathcal H$. Multiplying its coefficients by any nonzero maximal minor puts them in $R$ by the column formula of Section~\ref{sec:arithmetic}. These minors generate $R$ by Lemma~\ref{lem:minors}. For the second, if $\sum_i a_i f_i=1$, then $v=\sum_{i,j} a_i v_j\theta_{ij}$ in column notation. It follows that $IR=(b_0)$, so $w(b_0)=\omega(I)$.

In the initial chart, expand $\alpha$ in the exterior products of $dx_i/x_i$ for $1\le i\le r$. The matrix $(D_jx_i/x_i)_{1\le i,j\le r}$ has entries of weight at most zero. Its determinant is a nonzero element of $K$ times $f_0/\prod_{i>0}x_i$, of weight zero. Its inverse therefore also has entries of weight at most zero. By multilinearity each nonzero coefficient $g$ of this expansion has $w(g)\le w(b_0)$.

By Lemma~\ref{lem:idealweight} we may fix a descending chart deep enough for \eqref{eq:idealdegree} to hold for all these coefficients and every pair of labels in the same chart. Use the coordinates and partial derivatives of this chart for the rest of the argument. For a pair $i,j$ write $u,v$ for the two coordinates and $z$ for the others. Set $J_1=K(z)$ and use \eqref{eq:pairparam} over $J_1(\lambda)$. Write $d=d_{ij}(D_I)$. Expand $\alpha$ in the exterior products of
\[
 dt/t,\quad dz_a\quad (1\le a\le r-1).
\]
The coefficients belong to $J_1(\lambda)[t,t^{-1}]$. In fact the original coordinates are polynomials in the new coordinates, and differentiating their Laurent expressions with respect to $z_a$ at fixed $t$ differentiates the coefficients by separable extension. Each coefficient has pole order at most $d$ at zero and infinity. To see this, use the earlier logarithmic expansion and Lemma~\ref{lem:conicdegree} together with \eqref{eq:idealdegree}. In the displayed basis the coefficients of the logarithmic differential of a nonzero rational function are regular at both ends. In a local variable $\tau=t$ or $1/t$, write the function as $\tau^j$ times a quotient of polynomials with nonzero constant terms. Its logarithmic differential is $j\,d\tau/\tau$ plus a difference of logarithmic differentials of units.

These Laurent coefficients generate the extension of $I$ to $J_1(\lambda)[t,t^{-1}]$. Indeed, the two partials in $u,v$ cannot vanish together on the conic. Their simultaneous vanishing would give $u=v=h$ and $T+V^2/(U-2)=0$. Thus they generate the unit ideal, since a nonunit common factor of two Laurent polynomials has a nonzero root over the algebraic closure. In the Laurent polynomial ring the Euclidean algorithm applies
after multiplying each argument by a suitable power of $t$.
The tangent columns are consequently generated by the skew pairs $\theta_{ab}$ as above. The same holds for the original pairs after the change of chart, by the chain rule for the polynomial substitutions and their inverses. Another basis of the tangent module is $t\partial_t$ together with the $\partial_{z_a}$ at fixed $t$. In detail, a tangent column gives a derivation on the coordinate ring with values in the Laurent ring, since the only relation is $f$. It extends across the inverted base polynomials by the quotient rule, and across $\lambda$ by differentiation of its separable equation. Its values on $z_a$ and $t$ then determine it, and $t$ is a unit. Conversely the indicated derivations preserve the Laurent ring. Evaluating $\alpha$ on these generators proves the equality of ideals.

By Lemma~\ref{lem:conicdegree} the Laurent coefficients have $2d$ common zeros counted with minimum multiplicities away from the ends. Multiplying all of them by $t^{\lfloor d\rfloor}$ gives polynomials of degree at most $2\lfloor d\rfloor$. Let $G$ be their monic gcd. Since some coefficient is nonzero, the
count away from zero gives $2d\le\deg G\le 2\lfloor d\rfloor\le 2d$.
Thus $d$ is integral, $G(0)\ne0$, and every nonzero polynomial in the
list is a scalar multiple of $G$. The Laurent coefficients are therefore
proportional over $J_1(\lambda)$. After removing a common Laurent factor the kernel is given by a matrix over $J_1(\lambda)$ in the basis $t\partial_t,\partial_{z_a}$. Indeed the kernel has a basis of linear combinations of these
derivations with coefficients in $J_1(\lambda)$, by solving the
linear equations there. Each such combination commutes with
$t\partial_t$. Thus
\begin{equation}\label{eq:flowinv}
 [L_{ij},\mathcal V]\subseteq\mathcal V,\qquad
 L_{ij}=t\partial_t=\frac{f_i\partial_j-f_j\partial_i}{\lambda-\lambda^{-1}} ,
\end{equation}
where $[D,D']=DD'-D'D$ and the inclusion is taken after extension of scalars to $E(\lambda)$. The last equality follows by applying both sides to $u,v$ in \eqref{eq:pairparam}. The bracket rule $[D,aD']=D(a)D'+a[D,D']$ shows that the inclusion persists after further algebraic extension. Reversing the choice of the square root only changes the sign of $L_{ij}$.

\subsection{Three coordinates}
Fix any three coordinates $x,y,z$ in the chosen chart, denote the others by $q_i$, and set $J_0=K(q_i:i=1,\ldots,r-2)$. The equation is
\begin{equation}\label{eq:threecoords}
 f=x^2+y^2+z^2-a xyz+b(xy+xz+yz)+c_1=0,
\end{equation}
where
\[
 a=A\prod_i q_i-B\sum_i\prod_{j\ne i}q_j,\qquad
 b=B\prod_i q_i,\qquad c_1=C+\sum_i q_i^2.
\]
Each pair among $x,y,z$ is algebraically independent over $J_0$. We have $a,b,b+1,b+2\ne0$, by independence of the $q_i$ and the signs of $A,B$. These assertions include the empty tuple, with $a=A$, $b=B$ and $c_1=C$.

Let $\mathcal P$ be the two-dimensional space of tangent vectors killing $J_0$. Write $L_z$ for the operator in \eqref{eq:flowinv} on $x,y$, and use $L_x,L_y$ likewise. For each $L=L_x,L_y,L_z$ we have
$[L,\mathcal V\cap\mathcal P]\subseteq\mathcal V\cap\mathcal P$
after extension of scalars, by \eqref{eq:flowinv} and the fact that $L$ kills $J_0$. Intersection commutes with field extension, as it is obtained by solving linear equations.

\begin{lem}\label{lem:noline}
The dimension of $\mathcal V\cap\mathcal P$ is different from one.
\end{lem}

\begin{proof}
Suppose the intersection is a line. Put
\[
 H_z=f_x\partial_y-f_y\partial_x,\qquad
 \Delta_z=(az-b)^2-4,\qquad z_0=(b+2)/a ,
\]
where subscripts on $f$ denote partial derivatives. Since $L_z=H_z/\sqrt{\Delta_z}$, any generator $W$ of the line, also after algebraic extension, satisfies
\begin{equation}\label{eq:bracketclear}
 \left(\Delta_z[H_z,W]+\tfrac12 W(\Delta_z)H_z\right)\wedge W=0 .
\end{equation}
This follows by expanding $[L_z,W]$ and multiplying by $(\sqrt{\Delta_z})^3$.

Use $y$ as the base variable in \eqref{eq:pairparam}, taking $(u,v)=(z,x)$. Thus
\[
 U=ay-b,\qquad h=\frac{by}{U-2},\qquad
 N=\frac{y^2+c_1+b^2y^2/(U-2)}{U^2-4},\qquad z=h+t+N/t .
\]
Over $J_0(y)(\lambda)(t)$ the plane $\mathcal P$ has basis $\partial_y,t\partial_t$ at fixed $t,y$ respectively, both killing $J_0$. We may take $W=t\partial_t$ or $W=\partial_y+g\,t\partial_t$. In the latter case $[t\partial_t,W]$ belongs to the line and kills $y$, so it vanishes. Therefore $t\partial_t g=0$ and $g\in J_0(y)(\lambda)$. Here a rational function with zero derivative in characteristic zero is constant in the variable, since its coprime numerator and denominator must each divide their own derivative. In both cases $W$ and $H_z$ preserve the Laurent ring over $J_0(y)(\lambda)$, by the tangent column calculation above.

For $z=z_0$, equation \eqref{eq:threecoords} becomes
\[
 (x-y)^2+bz_0(x+y)+z_0^2+c_1=0 .
\]
Its discriminant in $x$ is $(bz_0)^2-8bz_0 y-4(z_0^2+c_1)$. This is nonzero, since its coefficient of $y$ is $-8bz_0\ne0$. The two distinct roots thus have $f_x\ne0$. By the inverse substitutions \eqref{eq:pairparam} they give two distinct nonzero parameters $t_1,t_2$ over the algebraic closure of the base field. Evaluate the $(y,z)$ component of \eqref{eq:bracketclear} at either parameter. Since $\Delta_z=0$, $W(\Delta_z)=4a Wz$, $H_z y=f_x$ and $H_z z=0$, it gives
\[
 2a f_x(Wz)^2=0 .
\]
Hence $Wz=0$ at both points. But $t\partial_t z$ takes values $t_1-t_2$ and $t_2-t_1$, since $t_1t_2=N$. This excludes the first choice of $W$.

In the second case differentiate $h+t_i+N/t_i=z_0$ with respect to $y$ over $J_0$, extending the derivative to $t_i$ by separability. Subtracting $Wz=0$ at $t_i$ gives
\[
 (t_i-N/t_i)(t_i'/t_i-g)=0 .
\]
Thus $t_1'/t_1=t_2'/t_2$. The rational function
\[
 \frac{(z_0-h)^2}{N}=\frac{(t_1+t_2)^2}{t_1t_2}
\]
has zero derivative and lies in $J_0$. Its value at $y=\infty$ is $4$, since the leading terms of $h$ and $N$ there give $b/a$ and $1/a^2$ respectively. This forces $(t_1-t_2)^2=0$, a contradiction.
\end{proof}

\subsection{Comparison of the triples}
If one such plane $\mathcal P$ is contained in $\mathcal V$, the plane for any triple sharing two of its coordinates has nonzero intersection with $\mathcal V$. Indeed the two shared coordinates give a common nonzero $\theta_{ij}$. Lemma~\ref{lem:noline} puts the whole second plane in $\mathcal V$. Replacing one coordinate at a time, we see that $\mathcal V$ contains every $\theta_{ij}$, contrary to $s<r$. We conclude that $\mathcal V\cap\mathcal P=0$ for each triple. For $r=2$ this already contradicts $s>0$.

Suppose $r>2$. For any fixed triple the projection $v\mapsto(v(q_i))_i$ on $\mathcal V$ is injective. Select $s$ of these coordinates giving an isomorphism and normalize a basis of $\mathcal V$ so that its projection in the selected coordinates is the identity matrix. Each basis vector $v$ satisfies
\[
 [L_x,v]=[L_y,v]=[L_z,v]=0 .
\]
In fact each bracket belongs to the corresponding scalar extension of $\mathcal V$ by \eqref{eq:flowinv}, and has zero projection in the selected coordinates.

The elements of $E$ killed by $L_x$ form $J_0(x)$. Indeed, after adjoining the conic root $\lambda$, they belong to $J_0(x)(\lambda)$ by the description as $t\partial_t$. The conjugation interchanging $\lambda,\lambda^{-1}$ and $t,N/t$ fixes $E$ by \eqref{eq:pairparam}, so they belong to $J_0(x)$. Applying this calculation also to $L_y,L_z$ gives
\[
 v(q_i)\in J_0(x)\cap J_0(y)=J_0,\qquad
 v(x)=P_x(x),\quad v(y)=P_y(y),\quad v(z)=P_z(z)
\]
for rational functions $P_x,P_y,P_z$ over $J_0$. For example $L_x v(q_i)=L_x v(x)=0$ by commutation. The intersection equality follows from algebraic independence of $x,y$. In particular $v(J_0)\subseteq J_0$.

Differentiating \eqref{eq:threecoords} gives
\begin{equation}\label{eq:threeaff}
 f_x P_x(x)+f_y P_y(y)+f_z P_z(z)
 -v(a)xyz+v(b)(xy+xz+yz)+v(c_1)=0 .
\end{equation}
Suppose $P_x$ has a pole of order $m>0$ at a finite point $u$ over the algebraic closure of $J_0$. On each irreducible component of the fibre at $x=u$, both $y$ and $z$ are nonconstant, since the fibre equation has both square terms with coefficient one. The polynomial $2u-a yz+b(y+z)$ does not vanish identically on a component. For an irreducible quadratic the two polynomials are not proportional, and on any line component the slope is finite and nonzero, so $-a yz$ gives a nonzero quadratic term. Multiply \eqref{eq:threeaff} by $(x-u)^m$ and reduce on a component, clearing the remaining denominators which are nonzero at its generic point. Only the first term survives and is nonzero. This contradiction rules out finite poles of $P_x$ and, by symmetry, of the other two functions. All three are polynomials.

If their maximum degree is $d>1$, suppose $P_x$ has degree $d$ and denote the degree $d$ coefficients of $P_x,P_y$ by $a_x,a_y$. On the conic with $z$ fixed, \eqref{eq:pairparam} gives $x=t+O(1)$, $y=\lambda^{-1}t+O(1)$ at infinity with $\lambda+\lambda^{-1}=az-b$. Here $O(1)$ denotes terms of nonpositive degree in $t$. In \eqref{eq:threeaff} all terms except the first two have degree at most two. The coefficient of $t^{d+1}$ in the first two is
\[
 (2-(az-b)\lambda^{-1})a_x+
 (2\lambda^{-1}-(az-b))\lambda^{-d}a_y
 =(1-\lambda^{-2})(a_x-\lambda^{1-d}a_y).
\]
It is nonzero because $a_x\ne0$ and $\lambda$ is transcendental over $J_0$. Thus the three polynomials have degree at most one.

Write $P_x(x)=u_x x+w_x$ and similarly for the other two. Before imposing the relation, the left side of \eqref{eq:threeaff} is now a polynomial of degree at most three over $J_0$. It is a multiple of $f$ by localization of the original presentation, hence a scalar multiple. Comparing squares gives $u_x=u_y=u_z=u$ and multiplier $2u$. The coefficient of $yz$ gives $-a w_x+2ub+v(b)=2ub$, and similarly for $xz,xy$. Hence $w_x=w_y=w_z=v(b)/a$. The coefficient of $x$ gives $2(1+b)w_x=0$, so all translations vanish.

We have proved $v(x)/x=v(y)/y=v(z)/z$ for the normalized basis, hence for all $v\in\mathcal V$. Varying the triple shows that each such $v$ is proportional to the column of all the coordinates. That column is not tangent. Indeed, multiplying each coordinate by the corresponding partial of $f$ and summing multiplies the highest degree term by $r+1$ and the squares by two, so the result cannot be a multiple of $f$. This contradicts $s>0$. We have thus excluded every nonzero proper $K$-subspace of $\mathcal S(E)$ whose $\mathcal H$-span is defined over $E$.

\subsection{Evaluation at a function}
\begin{prop}\label{prop:image}
For $m\in E\setminus K$, the $K$-linear map
\[
 \mathcal S(E)\longrightarrow\mathcal H,\qquad D\longmapsto Dm
\]
is injective. Its image has dimension $r$ over $K$.
\end{prop}

\begin{proof}
Let $\mathcal V_m$ be the kernel. Since $K$ is relatively algebraically
closed in $\mathcal H$, the element $m$ is transcendental over $K$.
Extend it to a transcendence basis of $E$ and assign it derivative one.
The full rank of a short basis over $\mathcal H$ then implies
$\mathcal V_m\ne\mathcal S(E)$. Suppose $s=\dim_K\mathcal V_m>0$.
Choose a basis $D_1,\ldots,D_s$ of the kernel and put
\[
 P=(D_jx_i)_{0\le i\le r,\,1\le j\le s},\qquad E'=E(P).
\]
In each descending chart $y$, the coordinates $y_i$ and $D_j y_i$ generate $E'$ over $K$, by the chain rule and the polynomial inverse substitutions. They belong to $R$ and have weights bounded above by the largest weight of the chart. Selecting a maximal independent subset at arbitrarily large depths gives small bases of $E'$.

Let $U\in\mathcal S(E')$ kill $E$. We have $D_j(E)\subseteq E'$ by the quotient rule. The composite $U\circ D_j$ on $E$ is a $K$-derivation, since the two extra terms in the product rule vanish when $U$ kills $E$. It is short by applying both shortness conditions successively, and it kills $m$. Hence $U(P)=P B_U$ for some $s\times s$ matrix $B_U$ over $K$. Differentiating the columns of each maximal minor $\Delta$ gives $U\Delta=(\Tr B_U)\Delta$, since replacing a column by another existing column gives zero. Therefore $U$ kills all ratios of maximal minors with nonzero denominator.

Such $U$ span the space of $E$-derivations $E'\to\mathcal H$ over $\mathcal H$. In fact restriction is onto by Proposition~\ref{prop:short}, so its kernel has $K$-dimension $\trdeg_K E'-r$. A basis of this kernel remains independent over $\mathcal H$, and this is the dimension of the full relative derivation space by extension of a transcendence basis. Every ratio above is consequently algebraic over $E$, since a transcendental one could be included in a relative transcendence basis and assigned derivative one.
Proposition~\ref{prop:closed} puts these ratios in $E$.
Right multiplication of $P$ by the inverse of a nonsingular $s$-row
submatrix gives a matrix over $E$, since each entry is a signed ratio
of maximal minors. Its columns exhibit the $\mathcal H$-span of
$\mathcal V_m$ as the scalar extension of an $E$-space of derivations.
This contradicts the preceding result.
\end{proof}

\section{Comparison of two coordinate rings}\label{sec:rings}

Here and in Section~\ref{sec:recover}, $N_{\rm a}=r+1\ge3$ denotes the number
of active coordinates.

\begin{prop}\label{prop:ring}
Let $x$ and $y$ be two charts with parameters $(A,B,C)$ and
$(A',B',C')$, respectively, where all six parameters lie in $K$, with $A,A',B,B'>0$ and $C,C'\ge0$.
Suppose that their only relations over $K$ are generated by their
respective active equations and that
\[
 K[x_0,\ldots,x_r]=K[y_0,\ldots,y_r]\subset\mathcal H .
\]
Suppose also that on each side, before and after any finite sequence
of exchanges, the coordinates are positive integers and every three
have gcd one. Then the parameter triples agree. A finite sequence of root
exchanges and a permutation take $y$ to $x$.
\end{prop}

\begin{proof}
For active charts from \eqref{eq:main} the final hypotheses
follow from Lemma~\ref{lem:descent}.

\subsection{Reduction to two coordinates}
Write $x$ for the source tuple and $y$ for the target tuple. Choose two source coordinates $u,v$ and let $z$ denote the other $d=N_{\rm a}-2$
coordinates. Use $U,V,T$ of \eqref{eq:genericpair} and put $D=K[z]$.
For a nonzero element of the common ring let $\delta$ be its highest
Laurent exponent in \eqref{eq:pairparam}. It is nonnegative, since
the two extreme exponents are opposite. Moreover
\[
 \delta(g)=0\ \Longleftrightarrow\ g\in D\setminus\{0\},\qquad
 \delta(g)\le1\ \Longrightarrow\ g\in D+Du+Dv .
\]
Indeed, over $K(z)(\lambda)$ the spans of $1,t,t^{-1}$ and $1,u,v$
coincide by \eqref{eq:pairparam}. In the unique representative
$g_0(v)+u g_1(v)$, with $g_i\in D[v]$, division by the monic
quadratic in $u$ gives the same remainder before and after extending
the coefficients. This proves both assertions.

At least two $y_i$ have positive degree for $\delta$, since any $N_{\rm a}-1$
of them are algebraically independent by the monic quadratic relation.
Assume at least three have positive degree. Let $s$ be the sum of
their degrees, $m$ the largest and $m_2$ the second largest, with
multiplicity. Put $I=\{i:\delta(y_i)=0\}$. In degree $s$ the product
terms of the target equation have coefficient equal to the product
of the leading coefficients of the positive-degree entries times
\[
 -A'\prod_{i\in I} y_i+B'\sum_{i\in I}\prod_{j\in I\setminus\{i\}}y_j .
\]
This factor is nonzero by algebraic independence, including the case
$I=\varnothing$ when it equals $-A'$. Thus $s\le2m$. Two entries of
degree $m$ and a third of positive degree would violate this inequality.
The unique square of degree $2m$ must therefore be cancelled, giving
$s=2m$. Exchanging the entry of degree $m$, the product of the old and
new entries is the sum of the remaining squares, $C'$ and $B'$ times
the remaining product. It has degree at most
$\max(2m_2,s-m)<2m$. The new entry has degree less than $m$. Repetition
strictly decreases the nonnegative integer $s$ until precisely two entries
have positive degree.

Write the resulting target chart as $u',v',z'$. We have $K[z']\subset D$,
and $z$ is algebraic over $K(z')$ since the two sets of base coordinates
have the same cardinality and are independent. On the target conic a
Laurent polynomial of positive degree is transcendental over the coefficient
field, by the successive highest exponents of its powers. Applying the
degree-zero assertion to $z$ on this conic gives $K[z']=D$. Denote the
target coefficients of \eqref{eq:genericpair} by $U',V',T'$.

Invert $D\setminus\{0\}$ and adjoin to its fraction field both characteristic
roots, one for $U$ and one for $U'$. The resulting coordinate ring has two
Laurent parameters $t,t'$. Its units are nonzero constant multiples of
monomials, since the difference of the extreme exponents adds under
multiplication. Express each parameter in terms of the other. The product
of the two exponents is one, whence $t'$ is a constant times $t^{\pm1}$.
Both $u',v'$ have degree one in the first parameter and conversely.
The degree-one assertion in the two directions gives
\[
 \binom{u'}{v'}=M\binom{u}{v}+b,\qquad M\in\GL_2(D),\quad b\in D^2 .
\]
The two linear parts are inverse since $1,u,v$ are independent over $K(z)$.

\subsection{The linear part on the conic}
Substitution in the target equation gives $\rho$ times
\eqref{eq:genericpair} as a polynomial in $u,v$. Indeed, divisibility
follows from the defining relation, and both polynomials have degree two.
The inverse substitution gives $\rho\in D^\times=K^\times$. The determinants
of their quadratic parts give
\[
 U'^2-4=\eta^2(U^2-4),\qquad \eta=\rho/\det M .
\]
If $\eta^2\ne1$, the product $(U'-\eta U)(U'+\eta U)=4(1-\eta^2)$
is a nonzero constant, making both factors constant. This contradicts
$\deg U=d\ge1$. Hence $U'=\sigma U$ with $\sigma=\pm1$.

For this calculation multiply the second row of $M$ by $\sigma$.
The first column $(p,q)^t$ of the adjusted matrix satisfies
\[
 p^2-Upq+q^2=\rho .
\]
If neither entry vanishes, the degrees are unequal and the larger is
the smaller plus $\deg U$, since otherwise the term of highest degree
is unique. For $\deg p>\deg q$, the target exchange
$u'\mapsto U'v'-V'-u'$ replaces $p$ by $Uq-p$. From
$p(Uq-p)=q^2-\rho$ this is zero or has degree less than $\deg q$.
For $\deg q>\deg p$ exchange $v'$ in the same way. After finitely many
exchanges and possibly a transposition, the first column is $(a,0)^t$,
where $a\in K^\times$ and $a^2=\rho$. For the second column $(p_2,q_2)^t$,
the determinant and the mixed term give
\[
 q_2=\pm a,\qquad 2p_2-Uq_2=-Ua .
\]
For $q_2=a$ the adjusted matrix is $aI$. For $q_2=-a$ we have $p_2=-Ua$,
and exchanging $u'$ gives $-aI$. Replacing $a$ by $-a$ in the latter case,
the actual linear part is $\operatorname{diag}(a,\sigma a)$.

\subsection{The centres and the remaining coordinates}
The unique centre of the first quadratic is $(h,h)$ with $h=V/(U-2)$,
as seen by setting its two partial derivatives equal to zero. The second
has centre $(h',h')$ with $h'=V'/(U'-2)$. These centres correspond under
the affine substitution. Thus $h'-ah$ and $h'-\sigma ah$ both lie
in $D$. But $h\notin D$, since $U-2$ and $V$ have the same degree
and are not proportional. Indeed the constant coefficient of $U-2$ is
$-B-2$ when $d=1$ and $-2$ otherwise, while that of $V$ is zero.
If $\sigma=-1$, subtraction would give $2ah\in D$. Hence $\sigma=1$
and the translation entries both equal $b_0=h'-ah$.
The centres and the values of the quadratics there give
\[
 V'=aV+(U-2)b_0,\qquad
 T'=a^2T-2aVb_0-(U-2)b_0^2 .
\]
Indeed $T'+V'^2/(U-2)=a^2(T+V^2/(U-2))$. If $b_0$ has degree $j>0$
and leading homogeneous part $b_*$, the term of highest degree on the
right in the formula for $T'$ is $-A(\prod_i z_i)b_*^2$, since $d+2j$
exceeds both $2$ and $d+j$. It is negative at some positive point,
whereas the highest part of $T'=C'+\sum_i(z'_i)^2$ is a sum of squares.
Indeed, the squares of the leading forms of maximal degree cannot cancel
over an ordered field. Some such form is nonzero at a positive point,
by the one-variable root bound applied successively. Thus $b_0$
is constant. It follows that $V'=B'\prod_i z'_i$ has degree at most $d$.
Each of the $d$ factors is nonconstant, so each has degree one.

\subsection{Elimination of translations and dilations}
The substitution in all $N_{\rm a}$ coordinates is now affine. The homogeneous
terms of degree $N_{\rm a}$ show that the product of its linear parts is a nonzero
constant times $\prod_i x_i$. Each linear factor is prime, since after an
invertible linear change the quotient by it is a polynomial ring. Thus,
after reordering, $y_i=a_i x_i+b_i$ with $a_i\in K^\times$, $b_i\in K$.
The pure squares and the top product give
\[
 a_i^2=\rho,\qquad A'\prod_i a_i=\rho A.
\]
Put $\tau=B/A$ and $\tau'=B'/A'$. The coefficient of
$\prod_{j\ne i}x_j$ gives
$(B'-A'b_i)\prod_{j\ne i}a_j=\rho B$, hence $b_i=\tau'-a_i\tau$.

Put $w_i=x_i-\tau$, so $y_i-\tau'=a_iw_i$.
Writing $e_j(w)$ for the sum of the squarefree monomials of degree $j$
in the $w_i$, with $e_0=1$, the source equation becomes
\[
 \sum_i w_i^2+2\tau\sum_i w_i+N_{\rm a}\tau^2+C
 -A\prod_i w_i+A\sum_{s=2}^{N_{\rm a}}(s-1)\tau^s e_{N_{\rm a}-s}(w)=0 .
\]
In fact a monomial missing $s$ variables receives $-A\tau^s$ from the
product and $sB\tau^{s-1}$ from the terms omitting one variable if $s\ge1$.
Comparing coefficients of $w_i$ gives
\[
 \big(2\tau'+(N_{\rm a}-2)A'(\tau')^{N_{\rm a}-1}\big)a_i
   =\rho\big(2\tau+(N_{\rm a}-2)A\tau^{N_{\rm a}-1}\big).
\]
Thus all $a_i$ have the same positive value $a$. For $N_{\rm a}\ge4$ compare
the squarefree terms of degree $N_{\rm a}-2$. We obtain
$A'(\tau')^2a^{N_{\rm a}-2}=\rho A\tau^2$, hence $\tau'=a\tau$ by
$A'a^{N_{\rm a}}=\rho A$ and positivity. For $N_{\rm a}=3$ use $A'=A/a$ in the
linear coefficient identity. Cancelling $a^2/A$ gives
$B'(B'+2)=B(B+2)$, so $B'=B$ and again $\tau'=a\tau$.
All translations therefore vanish, and we obtain
\[
 y_i=a x_i,\qquad A'=a^{2-N_{\rm a}}A,\qquad B'=a^{3-N_{\rm a}}B,\qquad C'=a^2 C .
\]
The last equality follows by comparing constant terms. At each index
where all these equalities and the integer hypotheses hold, the reduced
denominator of $a$ divides all $x_i$, and its numerator divides all
$y_i$. Both are one by positivity and the gcd condition on three
coordinates. This gives $a=1$ in $K$.
\end{proof}

\section{Recovery of the cut and the ascending word}\label{sec:recover}

We work with the original equation \eqref{eq:main}. A cut has $N_{\rm a}\ge3$
active coordinates, including its maximum, and a multiset $S$ of frozen
coordinates. A suffix from the cut is either empty or starts by exchanging
a frozen coordinate and then has no two consecutive labels equal.
An exchange of a previously untouched frozen coordinate is called an
activation. The terminal function is the maximum at the cut for the
empty suffix, and the entry created at the last step otherwise.
It is a polynomial in the active coordinates over $K$ by the root
sum formula. With the actual integer values it is the terminal maximum
by Lemma~\ref{lem:descent}.

\begin{prop}\label{prop:recover}
Suppose two cuts for the same $n,k$ have the same active parameters
$A,B,C$, and their active coordinates agree after a finite sequence of
active exchanges and a permutation. If their terminal functions are equal
in the common active ring, the cuts and both ascending words agree up
to relabelling, with equal terminal multisets.
\end{prop}

\subsection{Degrees and labels}
Assign weight one to the terminal label and zero to every other label.
Read the word backwards. At an exchange record the weight $q$ of the
new entry, set the weight of the old entry to zero and add $q$ to the
weight of each retained label. Call these integer weights the backward
weights. They are independent of the logarithmic weights used for descent.
All recorded $q$ are positive if the last step creates the terminal
entry, since each step retains the entry created just before it.
We may also put a reduced word of exchanges of the original active
coordinates before the suffix. Here reduced means that consecutive
labels are distinct. If the designated entry is unchanged over a final
part of the word, that part may be deleted when computing this function.

Let $\beta_i$ be the initial backward weight of active label $i$.
For any distinct active $i,j$, the highest Laurent exponent of the
terminal function on their generic conic is
\begin{equation}\label{eq:backward}
 \delta_{ij}=\beta_i+\beta_j .
\end{equation}
To see this, start with degrees one on $i,j$ and zero elsewhere. Each
new degree is the sum of the retained degrees. While exchanges involve
only $i,j$ this follows from the two involutions of \eqref{eq:pairparam}.
The first exchange outside the pair gives degree two. Thereafter each
step retains the preceding maximum degree and at least one further
positive degree. The predicted new degree is thus strictly larger than
each old one. The coefficient in that degree is the product of the
leading coefficients at all retained positive-degree labels times
\[
 c\prod_{a\in I}x_a-k\sum_{a\in I}\prod_{b\in I\setminus\{a\}}x_b ,
\]
where $I$ indexes the retained zero-degree entries, with $x_a$ their
values. They are untouched, hence independent base variables or frozen
numbers at least one. Setting the base variables equal to one gives a
positive factor, as $c>nk$. This proves the degree rule. Its transpose
is precisely the backward weight rule, giving \eqref{eq:backward}.
For three distinct labels,
$2\beta_i=\delta_{ij}+\delta_{ih}-\delta_{jh}$. Thus the function
determines the initial backward weights of the active coordinates.

\subsection{The position of the cut}
Take the first chart as reference. Its active coordinates can be taken
to those of the second by a reduced word of active exchanges, with
permutations absorbed into the labels. Each chart has the full presentation of Section~\ref{sec:divisors}.
The common $A,B,C$ make the
active exchanges the same polynomials on both sides.
To compute the second function in the first active coordinates, attach
the second frozen multiset to the first active tuple. This tuple
satisfies \eqref{eq:main} because the three parameters agree.
If the first suffix begins with an activation, all its initial active backward weights
are positive. A representation starting with a nonempty
reduced word of active exchanges has weight zero at its first label. For
an empty suffix truncate the preceding word at the last production of
the designated coordinate. If it was never changed, the weight vector
is a unit vector and has zero entries as well. By \eqref{eq:backward},
the second suffix must also begin with an activation and the intervening
active word is empty. The same conclusion holds if the second suffix begins with an activation, by symmetry.

Suppose both suffixes are empty. The common function is a coordinate
of the first chart. If the intervening word exchanges the designated
label of the second chart, truncate it at the last such exchange.
The sum of the active backward weights after undoing that step is
$N_{\rm a}-1>1$. Each further reverse step increases it by $(N_{\rm a}-2)q$.
This contradicts \eqref{eq:backward}, which gives the unit vector of
the first chart. Thus the designated label is unchanged throughout
and is the first maximum. A nonempty intervening word would exchange
a smaller entry first, then always retain the latest maximum. Applied
to the first integer solution, this would give a final active entry
larger than the common maximum. The word is therefore empty.

In both cases the active tuples already coincide up to permutation.
Now $B/k$ is the frozen product and $(c-Ak/B)/k$ is the frozen
reciprocal sum. Thus the whole solutions at the cut have the same
$W,J$ of Lemma~\ref{lem:WJ}. Apply that lemma at ordinary indices where
these equalities hold, and cancel the common active entries from the
two multisets. There are only finitely many permutations of the frozen
labels, so one matches the frozen entries on a set in $\mathcal U$.

\subsection{A specialization for an initial segment}
We next recover the successive exchanges from the common function.
Call a label used if it was originally active or has been activated.
We first construct a specialization which permits cancellation at a
prescribed step.

\begin{lem}\label{lem:prefix}
Let a nonempty initial segment of a suffix end by exchanging label $h$.
For any $V_0>0$ in $K$ there exist a commutative $K$-algebra $S_0$,
a nonzero divisor $T_0$ in it, a homomorphism from $S_0$ to a field
sending $T_0$ to zero, and a specialization of the active ring into
$S_0[1/T_0]$ with the following properties. At the end of the segment
two used labels $u,v$ other than $h$ have values which, on multiplication
by $T_0$, belong to $S_0$ with nonzero images. All other values belong
to $S_0$ and their images $z_i$ are positive elements of $K$ satisfying
\begin{equation}\label{eq:prescribed}
 z_h=V_0,\qquad \sum_{i\notin\{u,v,h\}}\frac1{z_i}=\frac ck .
\end{equation}
For the empty segment we can choose any two active labels $u,v$ and
any frozen label $h$, taking $V_0$ to be its given value.
\end{lem}

\begin{proof}
Choose two active labels and form a triple with the first exchanged
label. Take the longest initial block of steps involving only this triple.
If there is a next step, remove the label last exchanged in the block
and insert the label of that next step. It comes from outside the triple
by maximality. Repeat with the new triple until the segment is exhausted.
Let $p$ be the number of blocks. Each block starts by exchanging the
label just inserted, with the first activated label playing this role
for the first block. The two labels carried from one block to the next
are used labels.

Work first in $K[Y,a_1,\ldots,a_p][[T_0]]$. Denote the labels outside
the $j$th triple by $O_j$ and prescribe their values $z_i(T_0)$ there.
Use the notation
\[
 A_j=\left(\prod_{i\in O_j}z_i(T_0)\right)
       \left(c-k\sum_{i\in O_j}\frac1{z_i(T_0)}\right),\quad
 B_j=k\prod_{i\in O_j}z_i(T_0),\quad C_j=\sum_{i\in O_j}z_i(T_0)^2 .
\]
We arrange $A_j=T_0a_j$ as follows. There is at least one active
label outside the first triple. Leave one such value to be determined,
set all other outside active values to one, and keep the outside frozen
values. For a set $I$ of fixed outside values with product $P_I$ the
coefficient after adding a further value $z$ is
\[
 P_I\left(c-k\sum_{i\in I}1/z_i(T_0)\right)z-kP_I .
\]
For the first choice this has positive slope and negative constant
term. Thus we can solve for the undetermined value and its constant
coefficient is positive.

In passing to block $j+1$ let $b$ enter the triple and $d$ leave.
Take $I=O_j\setminus\{b\}$. Since $A_j(0)=0$, the slope in the last
display has constant coefficient $P_I(0)k/z_b(0)>0$. Prescribe the exit
value of $d$ by solving $A_{j+1}=T_0a_{j+1}$, giving
$z_d(0)=z_b(0)$. The other outside values are unchanged. This also
gives $B_{j+1}(0)=B_j(0)$. For the last block prescribe the exit value
of $h$ to be $V_0$. All divisions used here are by series with constant
coefficient in $K^\times$, and all the prescribed constant coefficients
are positive in $K$.

We impose equations to realize these prescriptions. After multiplying
the three entries by $T_0$, the equation in block $j$ is
\[
 X_1^2+X_2^2+X_3^2+B_j(X_1X_2+X_2X_3+X_3X_1)
 +T_0^2C_j-a_jX_1X_2X_3=0 .
\]
Its exchange in the first entry is
\begin{equation}\label{eq:scaledexchange}
 X_1\longmapsto a_j X_2X_3-B_j(X_2+X_3)-X_1 ,
\end{equation}
and similarly in the other entries. Start with $1,Y,T_0 f_*$, where
$f_*$ is the first activated value. Let $E_0$ be the left side of
the scaled equation on these three entries. In each block compute all
exchanges by \eqref{eq:scaledexchange}. Let $E_j$ be the scaled value
of the last exchanged entry minus $T_0$ times the prescribed exit value.
Carry the other two scaled entries into the next block, adjoining $T_0$
times the value of its entering label.

Write $e_j$ for reduction of $E_j$ modulo $T_0$. We have
$e_0=Y^2+B_1(0)Y+1$, so $Y$ is a unit modulo this polynomial.
We prove successively that each $e_j$ has positive degree in $a_j$,
unit leading coefficient modulo the preceding equations, and no
dependence on later parameters. Each prescribed exit value is multiplied by
$T_0$, and every outside value reduces to a constant in $K$.
At the start of a block the reduced
entries are $X,X',0$, with $X,X'$ units in the algebra of the preceding
parameters. The first exchange gives $a_jXX'-B_j(0)(X+X')$. After
this, each new degree in $a_j$ is one plus the sum of the retained
degrees. In fact the preceding highest degree is retained, so this degree
is strictly larger than all earlier ones and the leading coefficient
remains a unit. This proves the assertions for $e_j$.

To check the unit condition for the next block, form the quotient by
$e_0,\ldots,e_j$ in the variables through $a_j$. It is a nonzero
finite-dimensional $K$-algebra, since division by a polynomial of positive
degree with unit leading coefficient leaves a free module on the lower
powers. At the end of the block the exit entry is zero in this quotient.
The other two entries $X,X'$ satisfy $X^2+(X')^2+B_j(0)XX'=0$ since
the exchanges preserve the scaled equation. This equation also holds
at the start of the next block because the reduced $B_j$ agree.
In any residue field, vanishing of one entry would force both to vanish.
Reversing the exchanges would give three zero entries at the start,
contrary to the inductive unit condition. Thus both entries are units.
Indeed a nonunit generates a proper ideal contained in an ideal maximal
among proper ideals, by finite dimension. This completes the induction.

Let $S_0$ be the quotient of the series ring by $E_0,\ldots,E_p$.
At each successive quotient $T_0$ remains a nonzero divisor. If
$T_0 g=E_j b$ in the preceding quotient, reduction modulo $T_0$ gives
$e_j\bar b=0$. A polynomial with unit leading coefficient is a nonzero
divisor, also with the later variables adjoined, so $b=T_0b'$.
Cancellation gives $g=E_j b'$. This proves the assertion by induction.
Now $S_0/T_0S_0$ is the nonzero finite-dimensional algebra constructed
above. Reduction modulo any of its maximal ideals gives the desired
field. In $S_0[1/T_0]$, the equations $E_j=0$ ensure that the blocks
are consecutive parts of the same word, and $E_0=0$ gives the active
equation. The two entries other than the exit entry in the last triple
give $u,v$, and $A_p(0)=0$ gives \eqref{eq:prescribed}.

For the empty segment use the triple $u,v,h$, solve for the one
outside active entry with $A_1=0$, and impose only $E_0=0$ on the
scaled triple $1,Y,T_0 V_0$. The same argument with $e_0$ proves the
assertion.
\end{proof}

\subsection{Reading the next exchange}
At the end of the segment in Lemma~\ref{lem:prefix}, assign degree one
to $u,v$ and zero to all remaining entries. For the rest of the word
assign to each new entry the sum of the retained degrees. If an entry
has assigned degree $a$, its value multiplied by $T_0^a$ belongs to
$S_0$. Indeed, in the root sum each retained entry occurs at most once.
The subtracted entry has degree at most the new degree, with equality
possible only while exchanging the two initial positive-degree entries.
After the first exchange outside them the degrees strictly increase by
the same argument as for \eqref{eq:backward}.

Suppose the very next exchange is of a zero-degree entry reducing to
$g$. Reduce the new value multiplied by $T_0^2$. After dividing by the
product of the reduced scaled values of all retained entries, which are
nonzero, we get
\begin{equation}\label{eq:cancel}
 c-k\sum_{\text{retained entries of degree zero}}\frac1{z_i}
       =k\left(\frac1g-\frac1{V_0}\right).
\end{equation}
This follows from \eqref{eq:prescribed}. Every product omitting a
positive-degree entry contributes zero after scaling. If $g<V_0$, the
factor in \eqref{eq:cancel} is positive and the set in the sum only
shrinks at subsequent steps. Thus all subsequent scaled new entries
have nonzero reductions. If $g=V_0$, the first new reduction is zero.
Every later term at the assigned degree contains the scaled value
of the preceding new entry, since this entry is retained and has positive
degree. The subtracted old entry has smaller degree. The terminal
reduction in the assigned degree is therefore zero.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:recover}]
We have matched the cuts and the initial backward weights on the originally
active labels. Proceed along the common initial segment, supposing the exchanged
labels and the recorded weights have agreed so far. The backward weights
on all currently used labels agree. Indeed in the forward direction one
subtracts the recorded $q$ from the weights of the retained labels and
gives the new entry weight $q$.

If one suffix ends here, exactly one used label has positive
weight. A further step on the other side would force all retained
used labels, at least $N_{\rm a}-1\ge2$ of them, to have positive weight
just before the step. This is impossible. Otherwise, if a used label has
weight zero, it is the unique such label and must be exchanged next.
If all used labels have positive weight, an activation must occur.

Suppose the two activations were of distinct values $f_*>g$. In
Lemma~\ref{lem:prefix} take $V_0=f_*$, using the label of $f_*$ as
$h$ for the empty segment. The assigned terminal degrees of the two
continuations are equal, since each is the sum of the current backward
weights on $u,v$ by the transpose rule. At that degree the first scaled
terminal value reduces to zero and the second to a nonzero element by
\eqref{eq:cancel}. This is impossible. Indeed the two functions agree
in $S_0[1/T_0]$, and the map from $S_0$ into this localization is
injective because $T_0$ is a nonzero divisor. Thus the next exchange
agrees, after relabelling untouched equal entries if necessary.

It remains to compare its recorded weights. Suppose $q_1<q_2$.
Include this exchange in the common segment of Lemma~\ref{lem:prefix},
choosing $V_0$ larger than every still unused entry. The two labels $u,v$ are retained by this exchange. They were
already used before it, since a label first used in the last step
would be the exit label $h$.
Write $W_0$ for the sum of their backward weights just before the
exchange. Every retained used label had weight at least $q_2$, so
on the first side all used labels now have positive weight, including
the new entry of weight $q_1$. This cannot be the end, and the next
step must activate a new entry. Its value is less than $V_0$.
The first terminal value multiplied by $T_0^{W_0-2q_1}$ therefore has
nonzero reduction by \eqref{eq:cancel}. On the second side the assigned
degree is $W_0-2q_2<W_0-2q_1$, giving zero reduction after the same
multiplication. This again contradicts equality. Interchanging the sides
rules out $q_2<q_1$. Induction over the finite words proves the proposition.
\end{proof}

\subsection{Equality of the active fields}\label{sec:high}
\begin{prop}\label{prop:high}
Consider two sequences of solutions with the same $n$ and coefficient
sequence, and a common maximum $H$ of positive weight at the same scale. If both cuts have at least three active
coordinates, their final multisets agree on a set in $\mathcal U$.
\end{prop}
\begin{proof}
Write $E_1,E_2$ for the active fields and $L=E_1E_2$ for their
compositum in $\mathcal H$. All three have small bases by
Lemma~\ref{lem:stable} and Section~\ref{sec:arithmetic}.
By Proposition~\ref{prop:short} each restriction
$\mathcal S(L)\to\mathcal S(E_i)$ is surjective.
It is also injective. A derivation in its kernel kills $H$, which has
positive weight and belongs to both fields. Proposition~\ref{prop:image}
forces the restriction to the other field to vanish as well, so the
derivation vanishes on $L$. Hence
\[
 \trdeg_K L=\dim_K\mathcal S(L)=\dim_K\mathcal S(E_i)=\trdeg_K E_i.
\]
The extension $L/E_i$ is algebraic and finitely generated, hence finite.
Proposition~\ref{prop:closed} gives $E_1=L=E_2$, and
Proposition~\ref{prop:integral} identifies both rings with $L\cap R$.
The terminal functions both represent $H$ in that ring.
Proposition~\ref{prop:ring} identifies the parameters and relates
the charts by exchanges and a permutation. Proposition~\ref{prop:recover}
now gives equality of the terminal multisets.
\end{proof}

\section{The case of two active coordinates}\label{sec:conic}

\subsection{Parametrization and differentiation}
Write $x>y$ for the two active entries. They have the same positive
weight. With $A,B,C$ from \eqref{eq:ABC} we have
\[
 x^2+y^2-Axy+B(x+y)+C=0 .
\]
Put
\[
 h=\frac B{A-2},\quad X=x-h,\quad Y=y-h,\quad
 C'=C+\frac{B^2}{A-2},\quad \Delta=A^2-4,\quad
 \lambda=\frac{A+\sqrt\Delta}{2},\quad N=\frac{C'}{\Delta}.
\]
Here $0<h<1/2$ by $A\ge(n+2k)P_S$, and $C'>0$.
The translated equation is $X^2+Y^2-AXY=-C'$. Since
$(\lambda X-Y)(\lambda^{-1}X-Y)=-C'$, putting
$Z=(\lambda X-Y)/\sqrt\Delta$ gives
\begin{equation}\label{eq:conic}
 x=h+Z+N/Z,\qquad y=h+\lambda^{-1}Z+\lambda N/Z.
\end{equation}
In particular $Z>0$ and $w(Z)=w(x)$ by
$(\lambda-1)X<\lambda X-Y<\lambda X$.
Thus $Z$ is transcendental over the algebraic constants over $K$.

Let $K(x,y)\subseteq F\subseteq\mathcal H$ and let
$\partial:F\to\mathcal H$ be a $K$-derivation satisfying the two
shortness conditions on $x,y$. Extend it to $F(\sqrt\Delta)$ with values
in $\mathcal H(\sqrt\Delta)$ by separability. It kills $\sqrt\Delta$.
The differentiated equation gives
\begin{equation}\label{eq:conicD}
 \begin{aligned}
 u&=\frac{\partial x}{AX-2Y}
   =\frac{Y\partial x-X\partial y}{2C'},\\
 (\partial x,\partial y)&=u(AX-2Y,2X-AY),\qquad
 \partial Z=\sqrt\Delta\,uZ .
 \end{aligned}
\end{equation}
Indeed $Y(AX-2Y)-X(2X-AY)=2C'$. The first quotient has weight
at most zero since $AX-2Y>(A-2)X$, and the second belongs to $R$.
Hence $u\in K$. In particular $\partial$ maps $K(x,y)$ to itself.
It also preserves $K(x,y)(\sqrt\Delta)$. For any fixed function
in the conic field the possible derivative values therefore span a space
of dimension at most one over $K$.

\subsection{Excluding a mixed pair}\label{sub:mixed}
Two sequences with common maximum $H$ of positive weight cannot
have two active entries on one side and at least three on the other.
The conic field has transcendence degree one and is finite
over $K(H)$, as $H$ has positive weight. The compositum is thus finite over
the higher rank field and has small bases. Restricting its short derivations
to the higher rank field and applying Propositions~\ref{prop:short}
and~\ref{prop:image} gives an image of dimension at least two on $H$,
contradicting \eqref{eq:conicD}.

\subsection{The two highest coefficients}
Use \eqref{eq:conic} with $Z$ replaced by a variable $V$, and apply a
return word. Its designated terminal entry, the last exchanged entry
or $x$ for the empty word, is a Laurent polynomial $P(V)$.

\begin{lem}\label{lem:positive}
The extreme exponents of $P$ are $D,-D$ for some $D\ge1$. The two
coefficients at $D,D-1$ are positive. The same assertions hold for
the trace
\[
 c\prod_{i\in I} x_i-k\sum_{i\in I}\prod_{j\in I\setminus\{i\}}x_j
\]
of any set $I$ of $n-2$ terminal labels containing a positive-degree entry.
\end{lem}
\begin{proof}
Initially both extremes of each active entry have exponent of absolute
value one and positive coefficient. The other entries have degree zero.
For an exchange write $S'$ for the retained constant entries and $Y_j$
for the retained positive-degree entries. The root sum is
\[
 A_{S'}\prod_j Y_j-B_{S'}\sum_j\prod_{l\ne j}Y_l,\qquad
 A_{S'}=P_{S'}(c-kJ_{S'}),\quad B_{S'}=kP_{S'}.
\]
The first exchange is of a constant and gives degree two. Subsequently
at least two positive-degree entries remain, one the previous maximum,
so the sum of the retained degrees exceeds every previous degree.
Indeed, after the first exchange the maximum degree $m$ is unique.
The old entry has degree at most $m-1$, while the retained degrees sum
to at least $m+1$. Thus both extreme coefficients are positive and
come from the first product.

For a positive-degree entry let $b_j$ be its leading coefficient and
$\rho_j$ the ratio of the next coefficient to $b_j$. The new ratio is
\[
 \sum_{\deg Y_j>1}\rho_j+
 \sum_{\deg Y_j=1}\frac{h-B_{S'}/A_{S'}}{b_j}.
\]
Indeed degree-one entries are original entries, with constant term $h$.
As $S'\subseteq S$, we have $B_{S'}/A_{S'}\le B/A<h$.
The ratio is positive by induction. The trace has the same product
formula without the subtracted old entry, and the same ratio computation
applies even for one positive-degree entry.
\end{proof}

\begin{prop}\label{prop:identity}
Suppose both cuts have two active entries and their terminal maxima
coincide at $H$. Then $\Delta_2/\Delta_1$ is a square in $K$, the two terminal
degrees coincide, and
\begin{equation}\label{eq:identity}
 P_1(Z_1 v)=P_2(Z_2 v)
\end{equation}
as Laurent polynomials in $v$.
\end{prop}
\begin{proof}
The compositum is finite over $K(H)$. Apply the last assertion of
Proposition~\ref{prop:short} with transcendence basis $H$ and a list
including the four active entries. The resulting derivation satisfies
$\partial H\ne0$, since otherwise it would vanish on the compositum.
By \eqref{eq:conicD} it preserves both fields, so it extends to their
compositum with both square roots adjoined as a derivation into that field.
Write $\beta_i=\sqrt{\Delta_i}\,u_i$. Each is nonzero since $H$ belongs
to either field, and each is killed by $\partial$. In
$P_1(Z_1)-P_2(Z_2)=0$ each nonzero term of exponent $j$ on side $i$
is an eigenvector of $\partial$ with eigenvalue $j\beta_i$.
For each distinct eigenvalue $\alpha$ apply
$\prod_{\alpha'\ne\alpha}(\partial-\alpha')$ over the other eigenvalues.
The terms with eigenvalue $\alpha$ sum to zero, since their common
multiplier is nonzero.

On either side every exponent gives a different eigenvalue.
Only the leading terms have weight $w(H)$, so they pair and give
$D_1\beta_1=D_2\beta_2$. This proves the square assertion, since
$u_1,u_2\in K^\times$. Matching eigenvalues now amounts to matching
$j/D_i$. The second largest such numbers are $1-1/D_i$ by
Lemma~\ref{lem:positive}. Thus $D_1=D_2$ and equality holds coefficient
by coefficient in \eqref{eq:identity}.
\end{proof}

\subsection{Common powers}
For an ordinary integer $A\ge3$, the integer $A^2-4$ lies strictly
between $(A-1)^2$ and $A^2$ and is not a rational square.
For two traces as in Proposition~\ref{prop:identity}, at almost every
index the two units $\lambda_i$ lie in the same real quadratic field.
Here \emph{almost every} refers to $\mathcal U$.
Here and in Section~\ref{sec:sync}, subscripts $1,2$ distinguish
the two solutions. We suppress the index of the sequences.
The following argument is at a single such index. The multiplicative
group generated by $\lambda_1,\lambda_2$ consists of positive units with
conjugate their reciprocal. Every element of the ring they generate
with their inverses is integral over $\Z$. Indeed the products
$\lambda_1^a\lambda_2^b$, $a,b\in\{0,1\}$, span it over $\Z$ by the
monic quadratic equations. Multiplication by a ring element is given on
these generators by an integer matrix. The adjugate identity applied to
this system shows that the monic characteristic polynomial annihilates
the element. Thus the trace of each group element is a rational algebraic
integer, hence an integer by clearing denominators. In a bounded interval
above one only finitely many traces and therefore only finitely many such
elements occur. Let $\eta$ be the smallest element of the group greater
than one. Dividing by an integral power puts any positive group element
in $[1,\eta)$, hence at one. We obtain
\begin{equation}\label{eq:unit}
 \lambda_i=\eta^{r_i},\qquad (r_1,r_2)=1,\qquad
 T=\eta+\eta^{-1}\in\Z,\quad T\ge3 .
\end{equation}
Coprimality follows since $\eta$ belongs to the generated group.

\section{Large coefficients}\label{sec:sync}

\begin{lem}\label{lem:sync}
Keep $n$ fixed and suppose $k\to\infty$ along $\mathcal U$. At each index
take two solutions and in each choose a multiset $S_i$ of $n-2$
labelled entries. Put $A_i=(c-k\sum_{f\in S_i}1/f)\prod S_i$,
$\Delta_i=A_i^2-4$ and $\lambda_i=(A_i+\sqrt{\Delta_i})/2$.
If $\Delta_2/\Delta_1$ is a rational square at almost every index,
there are fixed positive integers $e_1,e_2$ such that
$\lambda_1^{e_1}=\lambda_2^{e_2}$ at almost every index.
\end{lem}

\begin{proof}
Apply \eqref{eq:unit} at each index. Put $A_*=\max(A_1,A_2)$,
$r_*=\max(r_1,r_2)$, and
\[
 C_*=T^2-4,\qquad b_*=\frac{\eta^{r_*}-\eta^{-r_*}}{\eta-\eta^{-1}} .
\]
The quotients for successive exponents begin at $0,1$ and satisfy
$b_{j+1}=Tb_j-b_{j-1}$. Thus $b_*$ is an integer and
\begin{equation}\label{eq:pell}
 A_*^2-4=C_* b_*^2 .
\end{equation}
If $r_*$ is bounded, both exponents can be fixed on a set in $\mathcal U$,
giving the assertion with $e_1=r_2,e_2=r_1$. Otherwise $r_*\to\infty$
along $\mathcal U$ and $\log C_*=o(\log A_*)$ since
$\sqrt{C_*}<\eta$ and $\eta^{r_*}<A_*$.

For either selected set, descend at each index as long as the maximum
exceeds $F=\max S_i$. This leaves $S_i$ unchanged and ends with maximum
$F$. The product of the other entries of this tuple is at most $F$,
including when $F=1$. Hence $F\le P_{S_i}\le F^2$, and
$n+2k\le c-kJ_{S_i}\le c$. Consequently
\begin{equation}\label{eq:normtrace}
 (n+2k)F\le A_i\le cF^2 .
\end{equation}

Suppose first that $A_*\le(k+2)^j$ for some fixed $j$.
At each ascending step the maximum increases by a factor at least
$\mu\ge k+2$ by \eqref{eq:growth}. The two tuples with maxima
$\max S_i$ therefore have words of length at most $j$. Fix the words and selected labels on a set in
$\mathcal U$. Thus $A_i$ are integer polynomials in $k$, of positive
degrees $d_i$ and positive leading coefficients $a_i$ by \eqref{eq:normtrace}.
Since $A_i-1<\lambda_i<A_i$,
\[
 v=\lambda_1^{d_2}/\lambda_2^{d_1}
 \longrightarrow v_0=a_1^{d_2}/a_2^{d_1}.
\]
By \eqref{eq:unit}, $v$ is an integer power of $\eta$, so $v+v^{-1}$
is an integer. These integers have limit $v_0+v_0^{-1}$. An interval of
length less than one around the limit contains at most one integer, so
the sequence equals the limit on a set in $\mathcal U$.
The positive rational $v_0$ satisfies a monic integral quadratic with
constant coefficient one, so $v_0=1$. Hence $v=1$, as required.

Otherwise, for every fixed $j$ there is a set in $\mathcal U$ on which
$A_*>(k+2)^j$. Thus $\log(k+2)=o(\log A_*)$. Take a new scale $L'=\log A_*$ and construct
$\mathcal H',K',R',w'$ at this scale. Fix a side attaining $A_*$ and its $n-2$ selected labels
on a set in $\mathcal U$. All fields and derivations for the rest of
this proof are constructed anew using $L'$. We have $k,C_*\in K'$,
$w'(A_*)=w'(b_*)=1$. The tuple normalized in \eqref{eq:normtrace}
on the larger side has maximum of weight between $1/2$ and $1$.
Take its cut at this scale. The trace $A_*$ is a polynomial in the
active coordinates, since the selected entries are obtained by the
finite return word. Adjoin $b_*$ to the active field. For any derivation
at this scale short on $A_*,b_*$, differentiation of \eqref{eq:pell}
gives
\begin{equation}\label{eq:derpell}
 v_*=\frac{\partial A_*}{b_*}
     =\frac{C_*}{4}(A_*\partial b_*-b_*\partial A_*)\in K'.
\end{equation}
Indeed $A_*\partial A_*=C_* b_*\partial b_*$, whence
$C_* b_*(A_*\partial b_*-b_*\partial A_*)=4\partial A_*$.
The right side of the second equality in \eqref{eq:derpell} belongs
to $R'$ and the quotient has nonpositive
weight. If $r\ge2$, the extension by $b_*$ is finite. The restrictions
of its short derivations fill the short space of the active field.
The image on $A_*$ lies in $b_*K'$ by \eqref{eq:derpell}, contrary to
Proposition~\ref{prop:image}. Inequality \eqref{eq:nodouble} holds at this scale as well.

For $r=1$ take the finite-list derivation of Proposition~\ref{prop:short}
with basis $A_*$, including $A_*,b_*$ and the two active coordinates.
Then $v_*\ne0$. Now \eqref{eq:derpell} gives
$\partial A_*=v_* b_*$ and $\partial b_*=v_* A_*/C_*$.
Together with \eqref{eq:conicD} these formulas show that the derivation
takes values in the field generated by the active entries and $b_*$,
and extends to its quadratic field of parametrization. In particular
\[
 \partial^2 A_*=(v_*^2/C_*)A_*,\qquad
 \partial Z=\beta Z,\qquad \partial\beta=0 .
\]
Here $\beta=\sqrt\Delta\,u$ is nonzero, since otherwise the derivation
would kill the active field. At least one of the selected entries has
positive weight by \eqref{eq:normtrace} and hence positive degree.
Lemma~\ref{lem:positive} writes $A_*$ as a Laurent polynomial in $Z$
with nonzero coefficients at $D$ and $D-1$, for $D\ge1$. Comparing
coefficients in the second derivative gives both
$D^2\beta^2=v_*^2/C_*$ and $(D-1)^2\beta^2=v_*^2/C_*$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose there is a strictly increasing sequence of exceptional coefficients
$k$. At each coefficient choose two distinct sorted solutions with the least
possible common maximum $H$. Since $H\ge\mu$, we have $H\to\infty$.
For every fixed positive integer $j$ we have $H>(k+2)^j$ eventually.
Otherwise infinitely many pairs would have lengths at most $j$,
since \eqref{eq:growth} gives $H\ge\mu^a\ge(k+2)^a$ for a word of length $a$.
Among finitely many pairs two distinct canonical words would therefore
give the same maximum for infinitely many $k$, contrary to
Proposition~\ref{prop:finite} and the polynomial root bound.

Use $L=\log H$. Thus $k\in K$, and by Proposition~\ref{prop:high}
and the mixed-rank argument of Section~\ref{sub:mixed} both cuts have
two active entries. Apply Proposition~\ref{prop:identity} and
Lemma~\ref{lem:sync}, and put $\omega=\lambda_1^{e_1}=\lambda_2^{e_2}>1$.
This is algebraic over $K$. For a fixed positive integer $s$, perform
\[
 (x,y)\longmapsto (y,Ay-B-x)
\]
exactly $e_i s$ times on side $i$, keeping the order of the two places
for the return word. This operation is an exchange and a transposition,
so preserves positive integral solutions. In the parametrization \eqref{eq:conic},
\[
 x(Z/\lambda)=y(Z),\qquad
 y(Z/\lambda)=h+\lambda^{-2}Z+\lambda^2N/Z=Ay(Z)-B-x(Z),
\]
using $\lambda+\lambda^{-1}=A$ and $(A-2)h=B$.
Thus on side $i$ the new parameter is $Z_i\omega^{-s}$.

Both coordinates retain their positive weights and exceed all frozen
entries. The first is larger than the second since the leading term
of the difference is $(1-\lambda_i^{-1})Z_i\omega^{-s}>0$ and the
other term has negative weight. Reapply the two return words. Each
is ascending, because a nonempty word begins with a frozen entry
and has no immediate repetition. The maxima still coincide by
\eqref{eq:identity}. They are strictly less than $H$, since in
$P_1(Z_1)-P_1(Z_1\omega^{-s})$ the top term has a positive coefficient
multiplied by $1-\omega^{-sD}>0$, of weight zero, and dominates
all the others.

For each permutation some pair of corresponding terminal entries,
as Laurent polynomials in the multiplier $v$ of \eqref{eq:identity},
have nonzero difference at $v=1$. Each difference has exponents in
$[-D,D]$ by the increasing degrees. Multiplication by $v^D$ gives
a nonzero polynomial of degree at most $2D$, so at most $2D$ nonzero
values allow that permutation to identify the two tuples. The
$2Dn!+1$ values $\omega^{-s}$ for $1\le s\le2Dn!+1$ are distinct.
One of them leaves different multisets, producing a smaller repeated
maximum. All operations and comparisons for this choice involve only
finitely many equalities and inequalities, hence hold simultaneously
at an ordinary index. This contradicts minimality at that coefficient.
\end{proof}

\end{document}